\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage[capitalise,noabbrev]{cleveref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\crefname{hypothesis}{Hypothesis}{Hypotheses}
\Crefname{hypothesis}{Hypothesis}{Hypotheses}

\newcommand{\F}{\mathbb{F}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prb}{\Pr}
\newcommand{\eps}{\varepsilon}
\newcommand{\val}{\mathrm{val}}
\newcommand{\sdp}{\mathrm{sdp}}
\newcommand{\PCSP}{\mathrm{PCSP}}
\newcommand{\St}{\mathrm{St}}
\newcommand{\supp}{\mathrm{supp}}
\newcommand{\Unif}{\mathrm{Unif}}
\newcommand{\Inf}{\mathrm{Inf}}
\newcommand{\clip}{\mathrm{clip}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\ip}[2]{\langle #1, #2 \rangle}

\title{Exact Solvability Does Not Imply Robustness for Promise CSPs}
\author{Sepehr Elahi}
\date{December 16, 2026}

\begin{document}
\maketitle

\begin{abstract}
We give a conditional counterexample to Conjecture~1.5 of Brakensiek, Guruswami, and Sandeep and answer their related Sherali--Adams question under the same assumptions. A fixed nonsymmetric Boolean promise CSP is decided by the basic SDP and by a fixed level of Sherali--Adams. Yet for every $0<\eps<1$ there are finite instances with SDP error at most $\eps$ on every constraint and weak value below $1-10^{-4}$. These statements are unconditional.

Assuming bipartite Unique Games hardness, for each $0<\eps<2\cdot 10^{-5}$ it is NP-hard to distinguish strong value at least $1-\eps$ from weak value at most $1-2\cdot 10^{-5}$. This rules out deterministic polynomial-time robust algorithms unless $\mathrm{P}=\mathrm{NP}$ and randomized ones with an expected guarantee unless $\mathrm{NP}=\mathrm{RP}$.

The exact algorithm solves a rational linear system and colors each variable by its $7$-adic leading digit. A related coloring satisfies every constraint on a sphere, but every measurable coloring violates a constant fraction. The Boolean predicate has arity $2^{3\cdot 2^{32}}$. A gadget gives an arity-$12$ example over domains of sizes $3$ and $7$ with smaller gaps. The final section describes the use of AI and the scope of verification.
\end{abstract}

\section{Introduction}

Does an exact test for satisfiability also help when a few constraints are wrong? For ordinary finite-domain constraint satisfaction problems (CSPs), bounded width, decision by a fixed level of Sherali--Adams, and decision by the basic semidefinite programming (SDP) relaxation are equivalent. Assuming $\mathrm{P}\ne\mathrm{NP}$, they also characterize the existence of a deterministic polynomial-time robust algorithm \cite{BK16,DK13,BGS25}.

Brakensiek, Guruswami, and Sandeep \cite{BGS23,BGS25} conjectured that the equivalence between basic SDP decision and robustness extends to promise CSPs (PCSPs). They also asked whether exact decision by Sherali--Adams implies robustness \cite[\S7]{BGS25}. We give a single Boolean predicate pair for which both relaxations succeed at zero error, yet arbitrarily small SDP error is compatible with constant loss on the weak constraints. We prove computational hardness by a direct reduction from bipartite Unique Games.

We briefly recall the terms in the statements below; full definitions appear in \cref{sec:prelim,sec:exact,sec:twelve}. For a single-predicate PCSP template $(P,Q)$ over domains $(D_1,D_2)$ and an instance $\Phi$, $\val_P(\Phi)$ and $\val_Q(\Phi)$ denote the maximum fraction of constraints satisfied by a strong assignment ($V\to D_1$) and by a weak assignment ($V\to D_2$). The basic SDP relaxation (\cite[\S2.2]{BGS25}) assigns label vectors to the variables and a local distribution to each constraint, with a strong error $\eps_j\in[0,1]$ on the $j$-th constraint, and has normalized value $\sdp(\Phi)=1-\frac{1}{m}\min\sum_{j=1}^m\eps_j$. The basic SDP \emph{decides} $\PCSP(P,Q)$ (\cite[Definition~2.15]{BGS25}) if $\sdp(\Phi)=1$ implies $\val_Q(\Phi)=1$; level $k$ of Sherali--Adams \emph{decides} it if the existence of consistent local distributions on all sets of at most $k$ variables, strongly supported on each constraint scope, implies $\val_Q(\Phi)=1$. A \emph{robust algorithm} (\cite[Definition~2.5]{BGS25}) receives $(\Phi,\eps)$ with $\val_P(\Phi)\ge 1-\eps$ and outputs a weak assignment satisfying at least a $1-f(\eps)$ fraction of the constraints, where $f(\eps)\to 0$ as $\eps\to 0$; we also consider randomized algorithms whose guarantee holds in expectation.

Our Boolean template $(P_n,Q_n)$ (\cref{sec:exact}) has domains $\{\pm 1\}$ and one predicate pair of arity $M=2^n$ indexed by $E_n=\{-1,1\}^n$. The strong relation $P_n$ consists of the $2n$ signed dictators $e\mapsto \pm e_i$. The weak relation $Q_n$ consists of all odd $w\colon E_n\to\{\pm 1\}$ agreeing with $\chi(s\cdot e)$ whenever $s\cdot e\neq 0$ in $\F_7$, for some $s\in\F_7^n\setminus\{0\}$, where $\chi$ is the quadratic character of $\F_7$. Fix
\[
N = 2^{32}, \qquad n_0 = 3N = 3\cdot 2^{32}, \qquad M_0 = 2^{n_0},
\]
and set $(P,Q) = (P_{n_0},Q_{n_0})$.

\begin{theorem}[Boolean template]\label{thm:boolean}
Let $(P,Q)=(P_{n_0},Q_{n_0})$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
\item \textup{(Exact.)} The basic SDP decides $\PCSP(P,Q)$. Level $M_0+1$ of Sherali--Adams decides $\PCSP(P,Q)$. There is a deterministic polynomial-time algorithm that accepts every strongly satisfiable instance and, whenever it accepts, outputs a weakly satisfying assignment. \textup{(}These hold for $(P_n,Q_n)$ for every $n\ge 1$, with $M_0$ replaced by $2^n$.\textup{)}
\item \textup{(Unconditional SDP gap.)} For every $\eps\in(0,1)$, there is a finite instance $\Phi_\eps$ in which every constraint has $M_0$ distinct variables, with a basic SDP solution of error at most $\eps$ on every constraint \textup{(}so $\sdp(\Phi_\eps)\ge 1-\eps$\textup{)}, and $\val_Q(\Phi_\eps) < 1 - 10^{-4}$.
\item \textup{(Hardness.)} Assume the Unique Games hypothesis \textup{(\cref{hyp:ug})}. For every $0<\eps<2\cdot 10^{-5}$, it is NP-hard to distinguish instances with $\val_P\ge 1-\eps$ from instances with $\val_Q\le 1 - 2\cdot 10^{-5}$.
\end{enumerate}
\end{theorem}

By item~(1), the error in item~(2) cannot be reduced to zero. The two cases in item~(3) are disjoint exactly because $\eps<2\cdot 10^{-5}$.

\begin{corollary}\label[corollary]{cor:norobust}
Assume the Unique Games hypothesis \textup{(\cref{hyp:ug})}. Then $\PCSP(P,Q)$ has no deterministic polynomial-time robust algorithm unless $\mathrm{P}=\mathrm{NP}$, and no randomized polynomial-time robust algorithm with an expected guarantee unless $\mathrm{NP}=\mathrm{RP}$. The same holds for the twelve-ary template $(P_\star,Q_\star)$ of \cref{thm:twelve}. Consequently, under \cref{hyp:ug} and the respective complexity assumption, the first assertion of \cite[Conjecture~1.5]{BGS25}, that a template decided by the basic SDP has a polynomial-time robust algorithm, fails, and the Sherali--Adams question of \cite[\S7]{BGS25} recalled above has a negative answer.
\end{corollary}

The Boolean template $(P,Q)$ has fixed but astronomically large arity $M_0 = 2^{3\cdot 2^{32}}$. In \cref{def:twelve} we define a single arity-$12$ predicate pair $(P_\star,Q_\star)$ with strong domain $\{0,1,-1\}$, weak domain $\F_7$, inclusion homomorphism, and $|P_\star|=8$. It has small arity and small domains, but it is not Boolean and its gap constants are much smaller. (We write $(P_\star,Q_\star)$ rather than $(P_{12},Q_{12})$, which denotes a member of the Boolean family.)

\begin{theorem}[Twelve-ary template]\label{thm:twelve}
Let $(P_\star,Q_\star)$ be the arity-$12$ template of \cref{def:twelve}, with strong domain $\{0,1,-1\}$, weak domain $\F_7$, and $|P_\star|=8$. Put $\kappa_0 = 8^{-n_0} = 2^{-9\cdot 2^{32}}$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=2pt]
\item \textup{(Exact.)} The basic SDP decides $\PCSP(P_\star,Q_\star)$. Level $13$ of Sherali--Adams decides it. There is a deterministic polynomial-time algorithm, based on rational linear algebra, that accepts every strongly satisfiable instance and, whenever it accepts, outputs a weakly satisfying assignment.
\item \textup{(Unconditional SDP gap.)} For every $\eps\in(0,1)$, there is a finite instance $\Psi_\eps$ with a basic SDP solution of error at most $\eps$ on every constraint and with $\val_{Q_\star}(\Psi_\eps) < 1 - 10^{-4}\kappa_0$.
\item \textup{(Hardness.)} Assume the Unique Games hypothesis \textup{(\cref{hyp:ug})}. For every $0<\eps<2\cdot 10^{-5}\kappa_0$, it is NP-hard to distinguish instances with $\val_{P_\star}\ge 1-\eps$ from instances with $\val_{Q_\star}\le 1 - 2\cdot 10^{-5}\kappa_0$.
\end{enumerate}
\end{theorem}

All constants are unoptimized. Both relaxations decide both templates, so nothing here separates the exact basic SDP from bounded-level Sherali--Adams; our examples do not resolve that question of \cite[\S7]{BGS25}. We also do not know a Boolean example of small arity.

\subsection*{The idea}

A weak assignment to $\PCSP(P_n,Q_n)$ is a $2$-coloring of the variables. Exact decidability is witnessed by an \emph{arithmetic} coloring. Requiring each constraint table to lie in the span of the dictators gives a homogeneous rational linear system. A perfect basic SDP solution, or a level-$(M+1)$ Sherali--Adams solution, yields a rational solution of this system with no zero coordinate, and coloring each variable by the quadratic character of the $7$-adic leading digit of its value (the residue modulo $7$ that remains after removing its power of $7$) weakly satisfies every constraint.

This coloring is highly discontinuous, and that is the source of the obstruction. On the unit sphere $S^{d-1}$ with $d\ge n$, place one constraint on the points $x_e(v)=n^{-1/2}\sum_{i=1}^n e_i v_i$ ($e\in E_n$) for every orthonormal $n$-frame $v$. These \emph{frame constraints} have a perfect vector solution: the uniform distribution on $P_n$ has means $0$ and second moments $(e\cdot e')/n=\ip{x_e(v)}{x_{e'}(v)}$, so one may take $v_0$ in a fresh dimension and $v_{x,\pm 1}=(v_0\pm x)/2$. A Hamel basis of $\R^d$ over $\Q$ gives a $2$-coloring of the sphere that satisfies every frame constraint (\cref{thm:sphere}(a)). Yet for $n=n_0$, every \emph{measurable} $2$-coloring violates more than a $10^{-4}$ fraction of the constraints on Haar-random frames (\cref{thm:sphere}(b)).

Measurable colorings fail for the following reason. Suppose a measurable coloring violated at most a $10^{-4}$ fraction of the frame constraints. Partition a random frame into three masked Walsh--Hadamard blocks, giving $3N$ orthonormal vectors $X_i,Y_j,Z_k$. If the frame constraint holds, the color of $(X_i+Y_j+Z_k)/\sqrt 3$ equals $\chi(\alpha_i+\beta_j+\gamma_k)$ whenever the sum of the hidden residues $\alpha_i,\beta_j,\gamma_k\in\F_7$ is nonzero. Use the $Z_k$ as probes, hold out four vectors of the first two blocks, and call the remaining vectors the anchors $A$. After changing the coloring on a null set to make it Borel, comparisons of probe strings define Borel maps $h_A,b_A,g_A$ into $\F_7$ on the unit sphere orthogonal to $A$. For a uniform orthonormal pair $(x,y)$ on that sphere, let $p(A)$ be the probability that $h_A(x)+b_A(y)\neq g_A((x+y)/\sqrt 2)$ and $D(A)$ the probability that $h_A(x)\neq h_A(y)$. Averaging over the anchors, we get $\E[p(A)]<1/8000$ and $\E[D(A)]>0.79$. This contradicts a geometric addition lemma (\cref{lem:addition}), which gives $D(A)\le 1760\,p(A)$ for every $A$; its proof uses that seven equal small steps sum to zero in $\F_7$ and that four chords of length $1/2$ bridge any orthonormal pair.

The three parts of \cref{thm:boolean} follow. For the SDP gaps (\cref{sec:sdp-gap}), take a fine finite net of $S^{n_0-1}$ as the variable set and snap Haar-random frames to it. Every labeling of the net pulls back to a measurable coloring of the sphere, so it violates more than a $10^{-4}$ fraction of the snapped constraints, while a perturbation of the perfect vector solution has error at most $\eps$ on each of them. For hardness, letting $d\to\infty$ turns the sphere statement into the same $10^{-4}$ bound for functions of correlated Gaussian vectors (\cref{cor:gaussian}), and this Gaussian form drives a direct long-code reduction from bipartite Unique Games (\cref{sec:hardness}). Finally, \cref{sec:twelve} simulates each constraint of $(P_{n_0},Q_{n_0})$ by a gadget of $8^{n_0}$ constraints of $(P_\star,Q_\star)$.

\subsection*{Assumptions}

Items~(1) and~(2) of \cref{thm:boolean,thm:twelve}, and \cref{thm:sphere,cor:gaussian}, are unconditional. We work in ZFC; the Hamel basis and its well-order are used only in \cref{thm:sphere}(a), which is not needed for the other results. Item~(3) of \cref{thm:boolean,thm:twelve} assumes the Unique Games hypothesis (\cref{hyp:ug}). This hypothesis is implied by the statement announced in the preprint \cite[Theorem~1.1]{OAI26} (see also the exposition \cite{Mos26}). We have not verified the proof of that statement and use \cref{hyp:ug} only as a hypothesis. \cref{cor:norobust} assumes in addition $\mathrm{P}\neq\mathrm{NP}$ for deterministic robust algorithms and $\mathrm{NP}\neq\mathrm{RP}$ for randomized robust algorithms with an expected guarantee.

\subsection*{Related work}

Barto and Kozik \cite{BK16} proved that bounded width implies robust solvability for CSPs, as conjectured by Guruswami and Zhou \cite{GZ12}. The converse under $\mathrm P\ne\mathrm{NP}$ follows from Dalmau and Krokhin \cite{DK13}. For the algebraic theory of PCSPs see \cite{AGH17,BG21,BBKO21}. Brakensiek, Guruswami, and Sandeep \cite{BGS23,BGS25} initiated the study of robust PCSP algorithms. Under the Unique Games Conjecture, they derive the hardness direction of their Conjecture~1.5 from Raghavendra's framework \cite{Rag08}. Our counterexample concerns the converse.

Brakensiek, Ciardo, Guruswami, Potechin, and \v{Z}ivn\'{y} \cite{BCGPZ26} established Unique Games hardness with loss of order $1/\log(1/\eps)$ for folded idempotent (1-in-3-SAT, NAE-SAT), which has a robust algorithm \cite{BGS25}. They also obtained loss $O(\sqrt{\eps})$ for Boolean templates admitting Majority polymorphisms of every odd arity. Cai, Jiang, and Zou \cite[Theorem~2.1 and p.~94]{CJZ26} give a dichotomy for symmetric Boolean templates in the folded idempotent setting, with conditional hardness, and leave the general conjecture open. Our strong predicate is nonsymmetric. Peng and Wu \cite[Theorem~1.1]{PW26} show that basic SDP decision for a finite Boolean template implies decision by the combined linear and affine integer relaxation BLP+AIP. This and their bounded-degree results \cite{PW26b} concern exact decision.

Guruswami and Li \cite[Theorem~3.14]{GL26} also pass from a measurable obstruction on the sphere to finite, almost-perfect SDP gaps and Unique Games hardness. Their theorem applies to folded idempotent Boolean PCSPs with a balanced interior inductive witness for the strong predicate. In particular, the witness distribution must have a positive definite second-moment matrix \cite[Definition~3.12]{GL26}. For every distribution on $P_n$, the second-moment matrix is a convex combination of $d_i d_i^\top$ for the $n$ dictators $d_i$, so its rank is at most $n<2^n$. Their criterion therefore does not apply. We use addition over $\F_7$ to handle this singular configuration and prove that both relaxations decide the exact problem.

Colorings by leading digits that avoid monochromatic solutions of homogeneous linear equations go back to Rado \cite{Rad33}. For a homogeneous linear equation with nonzero rational coefficients, the construction of Alexeev, Fox, and Graham \cite[proof of Proposition~37]{AFG07} transfers a coloring of $\Q^\times$ avoiding monochromatic solutions of every nonempty subequation to one of $\R^\times$ with the same property, by coloring the first nonzero coefficient in a well-ordered Hamel basis. We use the same basis construction in \cref{thm:sphere}(a). Nakajima, Verwimp, and \v{Z}ivn\'{y} \cite{NVZ26} recently obtained exact PCSP algorithms from Abelian embeddings. We do not claim that our exact algorithm is new in kind. In \cite{BGS25}, for Boolean templates in the folded idempotent setting, integrality gaps with perfect SDP value are equivalent to the non-existence, in some dimension, of folded idempotent sphere colorings respecting the template \cite[Lemma~5.6 and Corollary~5.7]{BGS25}, and non-existence is proved there with the sphere Ramsey theorem of Matou\v{s}ek and R\"{o}dl \cite{MR95}. Here a coloring of the frame constraints exists, and for $n=n_0$ only measurability fails. By contrast, Davies \cite{Dav26} shows that for unit-distance colorings of $\R^d$, $d\ge 4$, the measurable and ordinary chromatic numbers coincide; our colored frame constraints admit a $2$-coloring but no measurable $2$-coloring.

\subsection*{Organization}

\cref{sec:prelim} gives definitions and notation for $\F_7$ and $7$-adic leading digits. \cref{sec:exact} defines $(P_n,Q_n)$ and proves \cref{thm:boolean}(1). \cref{sec:sphere} proves \cref{thm:sphere} and \cref{cor:gaussian}. \cref{sec:sdp-gap} constructs the finite SDP gaps of \cref{thm:boolean}(2). \cref{sec:hardness} proves \cref{thm:boolean}(3) and \cref{cor:norobust}. \cref{sec:twelve} defines $(P_\star,Q_\star)$ and proves \cref{thm:twelve}. \cref{sec:open} lists remarks and open questions.

\section{Preliminaries}\label{sec:prelim}

Write $[m]=\{1,\dots,m\}$. Inner products $\ip{\cdot}{\cdot}$ and norms $\|\cdot\|$ are standard Euclidean.

\subsection{Promise CSPs and relaxations}

\begin{definition}[Promise templates and instances]\label[definition]{def:pcsp}
A \emph{promise CSP template} over finite domains $(D_1,D_2)$ is a finite family $\Gamma = \{(P_1,Q_1),\dots,(P_\ell,Q_\ell)\}$ with $P_r\subseteq D_1^{k_r}$, $Q_r\subseteq D_2^{k_r}$, and a fixed homomorphism $h\colon D_1\to D_2$ satisfying $h(P_r)\subseteq Q_r$ componentwise (in our two templates $D_1\subseteq D_2$ and $h$ is the inclusion). A template is \emph{Boolean} if $D_1=D_2=\{-1,1\}$.

An \emph{instance} $\Phi=(V,\mathcal{C})$ of $\PCSP(\Gamma)$ consists of a finite variable set $V$ and a finite nonempty list of constraints $\mathcal{C}=(C_1,\dots,C_m)$, where $C_j=(x_{j,1},\dots,x_{j,k_{r_j}})\in V^{k_{r_j}}$ has associated pair $(P_{r_j},Q_{r_j})\in\Gamma$. Repeated variables in a tuple and repeated constraints in $\mathcal{C}$ are allowed. Put $S_j=\{x_{j,1},\dots,x_{j,k_{r_j}}\}\subseteq V$ and $f(C_j)=(f(x_{j,1}),\dots,f(x_{j,k_{r_j}}))$. An assignment $\sigma\colon V\to D_1$ \emph{strongly satisfies} $C_j$ if $\sigma(C_j)\in P_{r_j}$; $\tau\colon V\to D_2$ \emph{weakly satisfies} $C_j$ if $\tau(C_j)\in Q_{r_j}$. For a single-predicate template $(P,Q)$,
\[
\val_P(\Phi) = \max_{\sigma\colon V\to D_1}\frac{1}{m}\sum_{j=1}^m \one\{\sigma(C_j)\in P\},
\qquad
\val_Q(\Phi) = \max_{\tau\colon V\to D_2}\frac{1}{m}\sum_{j=1}^m \one\{\tau(C_j)\in Q\}.
\]
\end{definition}

\begin{definition}[Basic SDP relaxation {\cite[\S2.2, Definition~2.15]{BGS25}}]\label[definition]{def:sdp}
Let $\Phi=(V,\mathcal{C})$ be an instance of $\PCSP(\Gamma)$ over $(D_1,D_2)$ with $m$ constraints $C_1,\dots,C_m$ and scopes $S_j\subseteq V$. A \emph{basic SDP solution} consists of a real Euclidean space $H$, a unit vector $v_0\in H$, vectors $v_{x,a}\in H$ ($x\in V$, $a\in D_1$), probability distributions $\lambda_j$ on $D_1^{S_j}$ ($j\in[m]$), and errors $\eps_1,\dots,\eps_m\ge 0$ satisfying, for all $j\in[m]$:
\begin{align*}
&\sum_{f\in D_1^{S_j}} \lambda_j(f) = 1,\quad \lambda_j(f)\ge 0, \qquad
\sum_{\substack{f\in D_1^{S_j} \\ f(C_j)\in P_{r_j}}} \lambda_j(f) = 1 - \eps_j, \qquad \ip{v_0}{v_0} = 1, \\
&\ip{v_{x,a}}{v_0} = \sum_{\substack{f\in D_1^{S_j} \\ f(x)=a}} \lambda_j(f), \qquad
\ip{v_{x,a}}{v_{y,b}} = \sum_{\substack{f\in D_1^{S_j} \\ f(x)=a,\; f(y)=b}} \lambda_j(f)
\qquad (\forall\, x,y\in S_j,\; a,b\in D_1).
\end{align*}
The \emph{basic SDP value} is $\sdp(\Phi) = 1 - \frac{1}{m}\min\sum_{j=1}^m \eps_j$. The minimum is attained: the conditions involve only the Gram matrix of $v_0$ and the vectors $v_{x,a}$ with $x$ in some scope, whose entries lie in $[-1,1]$, and they define a compact set. Thus a solution with $\eps_j\le\eps$ for all $j$ witnesses $\sdp(\Phi)\ge 1-\eps$, and $\sdp(\Phi)=1$ means that some solution has all $\eps_j=0$. The \emph{basic SDP decides} $\PCSP(\Gamma)$ if every instance $\Phi$ with $\sdp(\Phi)=1$ is weakly satisfiable, that is, some assignment weakly satisfies all its constraints.
\end{definition}

As in \cite[\S2.2]{BGS25}, the second-moment conditions apply only to pairs $x,y$ inside a common scope $S_j$; no off-scope nonnegativity is required.

\begin{definition}[Sherali--Adams hierarchy]\label[definition]{def:sa}
Let $\Gamma$ have maximum arity $r$, let $k\ge r+1$, and let $\Phi=(V,\mathcal{C})$ be an instance of $\PCSP(\Gamma)$. A \emph{level-$k$ Sherali--Adams solution} is a family of probability distributions $\{\mu_S\}_{S\subseteq V,\,|S|\le k}$ on $D_1^S$ such that: (i)~for all $T\subseteq S\subseteq V$ with $|S|\le k$, the $T$-marginal of $\mu_S$ equals $\mu_T$; and (ii)~for every constraint $C_j$ with scope $S_j$, $\mu_{S_j}$ is supported on $\{f\in D_1^{S_j} : f(C_j)\in P_{r_j}\}$. \emph{Level $k$ of Sherali--Adams decides} $\PCSP(\Gamma)$ if feasibility implies weak satisfiability.
\end{definition}

For $k\ge r+1$, feasibility in \cref{def:sa} is implied by acceptance of $\mathrm{SA}^k$ in \cite[\S2 and Appendix~A]{CZ23}, and feasibility at a higher level implies feasibility at any lower level.

\subsection{Robust algorithms and the Unique Games hypothesis}

\begin{definition}[Robust algorithms]\label[definition]{def:robust}
Let $f\colon [0,1]\to[0,1]$ be monotone nondecreasing with $\lim_{\eps\to 0^+} f(\eps)=0$. Following \cite[Definition~2.5]{BGS25}, a \emph{deterministic $f$-robust algorithm} for $\PCSP(P,Q)$ takes an instance $\Phi$ and a rational $\eps\in(0,1)$ with $\val_P(\Phi)\ge 1-\eps$ and outputs an assignment weakly satisfying at least a $1-f(\eps)$ fraction of the constraints. A \emph{randomized $f$-robust algorithm with expected guarantee} outputs a random assignment whose expected fraction of weakly satisfied constraints is at least $1-f(\eps)$; this is the form of guarantee of the algorithms in \cite[\S4]{BGS25}. An algorithm is \emph{robust} if it is $f$-robust for some such $f$, and \emph{polynomial-time} if its worst-case running time on inputs satisfying the promise is polynomial in the input size.
\end{definition}

A \emph{bipartite Unique Games instance} over alphabet $[q]$ is $G=(L,R,E,\{\pi_{uv}\}_{(u,v)\in E})$ where $L,R$ are finite disjoint vertex sets, $E\subseteq L\times R$ is a nonempty set of edges, and each $\pi_{uv}\colon[q]\to[q]$ is a bijection. Its value is $\val(G) = \max_{a\colon L\cup R\to[q]} \frac{1}{|E|}\sum_{(u,v)\in E}\one\{a(v)=\pi_{uv}(a(u))\}$. For $u\in L$ write $\deg(u)$ for the number of edges at $u$.

\begin{hypothesis}[Unique Games hypothesis]\label[hypothesis]{hyp:ug}
For all $\zeta,\delta\in(0,1/2)$, there exist an integer $q\ge 1$ and a deterministic polynomial-time reduction mapping every 3SAT formula $\varphi$ to a bipartite Unique Games instance $G$ over $[q]$ with $\val(G)\ge 1-\zeta$ if $\varphi$ is satisfiable and $\val(G)\le\delta$ if $\varphi$ is unsatisfiable.
\end{hypothesis}

\cref{hyp:ug} is a form of the Unique Games Conjecture of Khot \cite{Kho02} for unweighted bipartite graphs. It is implied by the statement announced in \cite[Theorem~1.1]{OAI26} (see also the exposition \cite{Mos26}): for all fixed $\zeta,\delta\in(0,1/2)$, that statement gives an $s\ge 1$ and a deterministic polynomial-time reduction from 3SAT to unweighted Unique Games instances on simple bipartite graphs whose constraints are translations of $\F_2^s$, with completeness at least $1-\zeta$ and soundness at most $\delta$; one identifies $\F_2^s$ with $[2^s]$ and orients each edge from left to right. We have not verified the proof in \cite{OAI26}, and we use \cref{hyp:ug} only as a hypothesis.

\begin{lemma}[Gap hardness excludes robust algorithms]\label[lemma]{lem:gap-to-robust}
Suppose there is a rational constant $\gamma\in(0,1)$ such that for every $0<\eps<\gamma$, distinguishing $\val_P(\Phi)\ge 1-\eps$ from $\val_Q(\Phi)\le 1-\gamma$ is NP-hard for $\PCSP(P,Q)$ under deterministic polynomial-time many-one reductions. Then $\PCSP(P,Q)$ has no deterministic polynomial-time robust algorithm unless $\mathrm{P}=\mathrm{NP}$, and no randomized polynomial-time robust algorithm with an expected guarantee unless $\mathrm{NP}=\mathrm{RP}$.
\end{lemma}

\begin{proof}
Suppose $\mathcal{A}$ is a polynomial-time $f$-robust algorithm. Fix a rational $\eps\in(0,\gamma)$ with $f(\eps)<\gamma/2$, and let $T(s)$ be a polynomial bound on the running time of $\mathcal{A}$ on inputs $(\Phi,\eps)$ of size $s$ satisfying the promise. Here the \emph{weak loss} of an assignment is the fraction of constraints it does not weakly satisfy. Given an instance $\Phi$, run $\mathcal{A}(\Phi,\eps)$ for at most $T(|(\Phi,\eps)|)$ steps; accept if it halts with an assignment $V\to D_2$ of weak loss strictly less than $\gamma$, and reject otherwise. On instances with $\val_Q(\Phi)\le 1-\gamma$, every assignment has weak loss at least $\gamma$, so this procedure never accepts. On instances with $\val_P(\Phi)\ge 1-\eps$, a deterministic $\mathcal{A}$ outputs an assignment of weak loss at most $f(\eps)<\gamma$, so the procedure always accepts; with the assumed NP-hardness this gives $\mathrm{P}=\mathrm{NP}$. A randomized $\mathcal{A}$ has expected weak loss at most $f(\eps)<\gamma/2$, so by Markov's inequality its weak loss is less than $\gamma$ with probability greater than $1/2$. The procedure is then a one-sided-error randomized polynomial-time algorithm for an NP-hard problem, which gives $\mathrm{NP}=\mathrm{RP}$.
\end{proof}

\subsection{The field \texorpdfstring{$\F_7$}{F7} and \texorpdfstring{$7$}{7}-adic leading digits}

Let $\chi\colon\F_7\to\{-1,0,1\}$ be the quadratic character: $\chi(0)=0$, $\chi(1)=\chi(2)=\chi(4)=+1$, $\chi(3)=\chi(5)=\chi(6)=-1$. Note $\chi(-a)=-\chi(a)$ and $\chi(ab)=\chi(a)\chi(b)$.

\begin{lemma}\label[lemma]{lem:chi-shift}
For every $a\in\F_7^\times$, as $x$ ranges over $\F_7$, $\chi(x)\chi(x+a)$ equals $-1$ for three values of $x$, $+1$ for two values, and $0$ for two values.
\end{lemma}

\begin{proof}
The product vanishes at $x\in\{0,-a\}$. For $x\in\F_7\setminus\{0,-a\}$, $y=(x+a)x^{-1}=1+ax^{-1}$ ranges bijectively over $\{2,3,4,5,6\}$, and $\chi(x)\chi(x+a)=\chi(y)$ equals $+1$ on $\{2,4\}$ and $-1$ on $\{3,5,6\}$.
\end{proof}

For $z\in\Q^\times$, write $z=7^{v_7(z)}a/b$ with $a,b\in\Z$ and $7\nmid ab$, where $v_7(z)\in\Z$ is the $7$-adic valuation; we set $v_7(0)=\infty$. Define the \emph{leading digit} $\lambda(z)=ab^{-1}\bmod 7\in\F_7^\times$ and \emph{color} $\kappa(z)=\chi(\lambda(z))\in\{\pm 1\}$. Both are invariant under multiplication by powers of $7$ and satisfy $\lambda(-z)=-\lambda(z)$, $\kappa(-z)=-\kappa(z)$. Write $\Z_{(7)}=\{a/b\in\Q : 7\nmid b\}$; if $u\in\Z_{(7)}$ has nonzero residue modulo $7$, then $v_7(u)=0$ and $\lambda(u)=u\bmod 7$.

\section{The signed-dictator template and its exact algorithms}\label{sec:exact}

\begin{definition}[Signed-dictator template]\label[definition]{def:pnqn}
For $n\ge 1$, put $E_n=\{-1,1\}^n$, $M=2^n$, and $d_i(e)=e_i$ ($i\in[n]$, $e\in E_n$). The Boolean template $(P_n,Q_n)$ has one arity-$M$ predicate pair indexed by $E_n$ over domains $\{\pm 1\}$ with the identity homomorphism:
\begin{itemize}[leftmargin=1.8em,itemsep=2pt]
\item $P_n = \{\pm d_i : i\in[n]\}$ \textup{(}$2n$ signed dictators\textup{)};
\item $Q_n$ consists of all $w\colon E_n\to\{\pm 1\}$ with $w(-e)=-w(e)$ for all $e\in E_n$, for which there exists $s\in\F_7^n\setminus\{0\}$ such that
\begin{equation}\label{eq:qn-rule}
w(e) = \chi(s\cdot e) \qquad \text{whenever } s\cdot e\neq 0 \text{ in } \F_7.
\end{equation}
\end{itemize}
\end{definition}

Clearly $P_n\subseteq Q_n$ (take $s=\pm$ a standard basis vector). For $n\ge 2$ the relation $P_n$ is not invariant under all permutations of its $M$ coordinates, so the template is not symmetric. It uses no negations, constants, or equality.

Given an instance $\Phi=(V,\mathcal{C})$ of $\PCSP(P_n,Q_n)$ with constraints $C=(x_e^C)_{e\in E_n}\in V^{E_n}$, observe that $d_1,\dots,d_n$ are orthogonal with $\sum_{e\in E_n} d_i(e)d_j(e)=M\delta_{ij}$. Let $W$ be a vector space over a field $F\supseteq\Q$. A tuple $w\in W^{E_n}$ has the form $w_e=\sum_{i=1}^n c_i e_i$ for some $c\in W^n$ (necessarily unique, with $c_i=M^{-1}\sum_{e'}e'_i w_{e'}$) if and only if
\begin{equation}\label{eq:span-eq}
M w_e - \sum_{i=1}^n e_i\sum_{e'\in E_n} e'_i w_{e'} = 0 \qquad \forall\, e\in E_n.
\end{equation}
Let $\mathcal{L}(\Phi)$ be the homogeneous integer linear system in unknowns $z=(z_x)_{x\in V}$ imposing \eqref{eq:span-eq} on $(z_{x_e^C})_{e\in E_n}$ for every $C\in\mathcal{C}$, and let $K(\Phi)\subseteq\Q^V$ be its rational solution space. Since $\mathcal{L}(\Phi)$ has rational coefficients, its real solution space is $K(\Phi)\otimes_\Q\R$, so a coordinate $z\mapsto z_x$ vanishes identically on $K(\Phi)$ if and only if it vanishes identically on the real solution space.

\begin{lemma}[Leading-digit rounding]\label[lemma]{lem:round}
If $z\in K(\Phi)$ satisfies $z_x\neq 0$ for all $x\in V$, then $x\mapsto\kappa(z_x)$ weakly satisfies every constraint of $\Phi$.
\end{lemma}

\begin{proof}
Fix $C=(x_e)_{e\in E_n}\in\mathcal{C}$ and let $c\in\Q^n$ be the unique vector with $z_{x_e}=\sum_{i=1}^n c_i e_i$. Since $z_{x_e}\neq 0$, $c\neq 0$. Put $r=\min\{v_7(c_i):c_i\neq 0\}$, $c'_i=7^{-r}c_i\in\Z_{(7)}$, and $s_i=c'_i\bmod 7\in\F_7$. By choice of $r$, $s\in\F_7^n\setminus\{0\}$. For every $e\in E_n$, $7^{-r}z_{x_e}=\sum_i c'_i e_i\in\Z_{(7)}$ reduces modulo $7$ to $s\cdot e$. Whenever $s\cdot e\neq 0$, $7^{-r}z_{x_e}$ is a $7$-adic unit with residue $s\cdot e$, so $\lambda(z_{x_e})=s\cdot e$ and $\kappa(z_{x_e})=\chi(s\cdot e)$. Also $z_{x_{-e}}=-z_{x_e}$ gives $\kappa(z_{x_{-e}})=-\kappa(z_{x_e})$ for all $e\in E_n$. Repeated variables are harmless because $\mathcal{L}(\Phi)$ already assigns one value $z_x$ per variable $x$.
\end{proof}

Consider the condition \textbf{(N)}: \emph{no coordinate $z\mapsto z_x$ ($x\in V$) vanishes identically on $K(\Phi)$.}

\begin{proposition}\label[proposition]{prop:exact-boolean}
Fix $n\ge 1$ and $M=2^n$. For every instance $\Phi=(V,\mathcal{C})$ of $\PCSP(P_n,Q_n)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item If $\Phi$ is strongly satisfiable, then \textup{(N)} holds.
\item If $\sdp(\Phi)=1$, then \textup{(N)} holds.
\item If $\Phi$ has a level-$(M+1)$ Sherali--Adams solution, then \textup{(N)} holds.
\item If \textup{(N)} holds, then $\Phi$ is weakly satisfiable; testing \textup{(N)} and finding a weak assignment run in deterministic polynomial time.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Any strong solution $\sigma\in\{\pm 1\}^V$ lies in $K(\Phi)$ with all coordinates nonzero.

(ii) Given a basic SDP solution $(v_0,\{v_{x,a}\},\{\lambda_j\})$ in $H$ with all $\eps_j=0$, any variable appearing in no constraint is unconstrained in $\mathcal{L}(\Phi)$ and trivially satisfies (N). For variables appearing in constraints, put $u_x = v_{x,+1}-v_{x,-1}$, and put $u_x=0$ for the other variables. On any constraint $C_j=(x_e)_{e\in E_n}$ with scope $S_j$, the second-moment conditions give $\ip{u_x}{u_{x'}}=\E_{f\sim\lambda_j}[f(x)f(x')]$ for all $x,x'\in S_j$; in particular $\|u_x\|^2=1$. For every linear form $\ell\in\R^{E_n}$ vanishing on $\mathrm{span}\{d_1,\dots,d_n\}$,
\[
\left\|\sum_{e\in E_n}\ell_e u_{x_e}\right\|^2 = \E_{f\sim\lambda_j}\!\left[\left(\sum_{e\in E_n}\ell_e f(x_e)\right)^2\right] = 0,
\]
since $\lambda_j$ is supported on $P_n$. Thus $\sum_e \ell_e u_{x_e}=0$ in $H$. For any fixed $y\in V$ appearing in some constraint, $z_x=\ip{u_x}{u_y}$ solves $\mathcal{L}(\Phi)$ over $\R$ with $z_y=\|u_y\|^2=1$, so the $y$-coordinate does not vanish identically on $K(\Phi)$.

(iii) Let $\{\mu_S\}_{|S|\le M+1}$ be a level-$(M+1)$ Sherali--Adams solution. For fixed $y\in V$, put $z_x=\E_{X\sim\mu_{\{x,y\}}}[X_x X_y]$, so $z_y=1$. For any constraint $C_j=(x_e)_{e\in E_n}$ with scope $S_j$, set $T=S_j\cup\{y\}$ ($|T|\le M+1$). By marginal consistency and strong support of $\mu_{S_j}$, any linear form $\ell$ vanishing on $\mathrm{span}\{d_1,\dots,d_n\}$ satisfies $\sum_e \ell_e z_{x_e}=\E_{X\sim\mu_T}[(\sum_e\ell_e X_{x_e})X_y]=0$. Thus $z$ solves $\mathcal{L}(\Phi)$ over $\R$ with $z_y=1$, giving (N).

(iv) If $V=\emptyset$ the empty assignment works. Otherwise, since $n$ is fixed, $\mathcal{L}(\Phi)$ has polynomial size and integer entries of absolute value at most $(n+1)M$. Gaussian elimination over $\Q$ computes a rational basis $b_0,\dots,b_{r-1}$ of $K(\Phi)$ in polynomial time with polynomial bit lengths, immediately testing (N). When (N) holds, $r\ge 1$ and each coordinate of $z(t)=\sum_{j=0}^{r-1} t^j b_j$ is a nonzero polynomial of degree $\le r-1$, having at most $r-1$ roots. Some $t^*\in\{1,\dots,|V|(r-1)+1\}$ avoids all roots; since $(t^*)^j$ has $O(|V|\log|V|)$ bits, we find $t^*$ and output $x\mapsto\kappa(z_x(t^*))$ (valid by \cref{lem:round}) in polynomial time.
\end{proof}

\begin{proof}[Proof of \cref{thm:boolean}\textup{(1)}]
Immediate from \cref{prop:exact-boolean}: (ii)+(iv) give basic-SDP decidability, (iii)+(iv) give level-$(M+1)$ Sherali--Adams decidability, and (i)+(iv) give polynomial-time exact decision and weak search.
\end{proof}

\begin{remark}[Negated literals and constants]\label[remark]{rem:folded}
In the folded idempotent setting of \cite[\S2.1--\S2.2]{BGS25}, \cref{prop:exact-boolean} still holds: introduce one extra unknown $z_*$ for $+1$, replace negated literals $\overline{x}$ by $-z_x$ and constants $b\in\{\pm 1\}$ by $b z_*$ (using $v_0$ in the SDP and $X_*=1$ in Sherali--Adams), state condition (N) for all coordinates including $z_*$, and divide the solution by $z_*$ before applying $\kappa$ (since $\kappa(\pm 1)=\pm 1$). The instances of \cref{thm:boolean}(2)--(3) use neither negations nor constants, so they also apply in the folded idempotent setting.
\end{remark}

\section{Colorings of the sphere}\label{sec:sphere}

For $d\ge n\ge 1$, let $\St(n,d)$ be the Stiefel manifold of orthonormal $n$-frames $v=(v_1,\dots,v_n)$ in $\R^d$ (identified with $d\times n$ matrices $v^\top v=I_n$), equipped with its unique $O(d)$-invariant (Haar) probability measure, which is also right-$O(n)$-invariant. For $v\in\St(n,d)$ and $e\in E_n$, define $x_e(v)=n^{-1/2}\sum_{i=1}^n e_i v_i\in S^{d-1}$, so $\ip{x_e(v)}{x_{e'}(v)}=(e\cdot e')/n$, and for $f\colon S^{d-1}\to\{\pm 1\}$ put $T_f(v)=(f(x_e(v)))_{e\in E_n}$. We call the requirement $T_f(v)\in Q_n$ the \emph{frame constraint} at $v$. A function on $S^{d-1}$ is \emph{measurable} if it is measurable for the completion of the rotation-invariant probability measure on $S^{d-1}$.

\begin{theorem}[Sphere coloring obstruction]\label{thm:sphere}
Let $d\ge n\ge 1$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em,itemsep=2pt]
\item There is a coloring $f\colon S^{d-1}\to\{\pm 1\}$ with $T_f(v)\in Q_n$ for every $v\in\St(n,d)$.
\item Let $n=n_0=3\cdot 2^{32}$. For every measurable $f\colon S^{d-1}\to\{\pm 1\}$,
\[
\Prb_{v\sim\mathrm{Haar}(\St(n_0,d))}[T_f(v)\notin Q_{n_0}] > 10^{-4}.
\]
\end{enumerate}
\end{theorem}

\begin{proof}[Proof of \cref{thm:sphere}\textup{(a)}]
Using the axiom of choice, fix a Hamel basis $B$ of $\R^d$ over $\Q$ and a well-order $\prec$ on $B$. Write each $x\in\R^d\setminus\{0\}$ uniquely as $x=\sum_{b\in B} q_b(x)b$ ($q_b(x)\in\Q$), let $b(x)=\min_\prec\{b\in B:q_b(x)\neq 0\}$, and set $f(x)=\kappa(q_{b(x)}(x))\in\{\pm 1\}$ on $S^{d-1}$. Then $f(-x)=-f(x)$. Given any frame $v=(v_1,\dots,v_n)$, put $w_i=v_i/\sqrt{n}\neq 0$, $b^*=\min_\prec\{b(w_i):i\in[n]\}$, and $c_i=q_{b^*}(w_i)\in\Q$. Then $c\neq 0$, and for every $e\in E_n$, $q_b(x_e(v))=0$ for all $b\prec b^*$ while $q_{b^*}(x_e(v))=c\cdot e$. Letting $r=\min\{v_7(c_i):c_i\neq 0\}$ and $s=7^{-r}c\bmod 7\in\F_7^n\setminus\{0\}$, whenever $s\cdot e\neq 0$ we have $q_{b^*}(x_e(v))\neq 0$, so $b(x_e(v))=b^*$ and $f(x_e(v))=\kappa(q_{b^*}(x_e(v)))=\chi(s\cdot e)$. Thus $T_f(v)\in Q_n$.
\end{proof}

\begin{remark}\label[remark]{rem:sphere-sdp}
The frame constraints have a perfect vector solution: the uniform distribution on $P_n$ has means $0$ and second moments $(e\cdot e')/n=\ip{x_e(v)}{x_{e'}(v)}$, so a unit vector $v_0$ in a fresh dimension and $v_{x,\pm 1}=(v_0\pm x)/2$ satisfy the conditions of \cref{def:sdp} with error $0$ on every frame. For Boolean templates in the folded idempotent setting, \cite[Lemma~5.6 and Corollary~5.7]{BGS25} show that a finite integrality gap with perfect SDP value exists if and only if, in some dimension, no folded idempotent coloring of the sphere respects all strong configurations relative to the reference vector; \cite{BGS25} proves such non-existence statements with the sphere Ramsey theorem of \cite{MR95}. The frame constraints are the configurations arising from the uniform distribution on the signed dictators. For them a coloring exists, and for $n=n_0$ only measurability fails. Avoiding monochromatic antipodal pairs is not the difficulty: coloring by the sign of the first nonzero coordinate is Borel and odd, so every frame table uses both colors, yet part~(b) still forces violations.
\end{remark}

\subsection{A geometric addition lemma}\label{sec:addition}

A \emph{uniformly rotated} copy of a fixed tuple $(w_1,\dots,w_k)$ in $\R^m$ is $(Ow_1,\dots,Ow_k)$ with $O\sim\mathrm{Haar}(O(m))$. Ordered orthonormal pairs, and pairs $(x,x')\in(S^{m-1})^2$ at fixed distance $\|x'-x\|=t\in(0,2)$ (\emph{chords of length $t$}, equivalently $\ip{x}{x'}=1-t^2/2$), each form a single $O(m)$-orbit, so ``uniform'' is unambiguous.

\begin{lemma}[Geometric addition lemma]\label[lemma]{lem:addition}
Let $m\ge 4$ and let $h,b_0,g\colon S^{m-1}\to\F_7$ be Borel. For a uniform ordered orthonormal pair $(X,Y)$ in $\R^m$, put $p = \Prb[h(X)+b_0(Y)\neq g((X+Y)/\sqrt 2)]$ and $D = \Prb[h(X)\neq h(Y)]$. Then $D \le 1760\,p$.
\end{lemma}

\begin{proof}
We proceed in seven steps.

\emph{Step 1: Discrete derivatives.} Fix $t\in(0,1/2]$, and set $R=\sqrt{1-t^2/4}$ and $\rho=t^2/(4-t^2)=t^2/(4R^2)\le 1/15$. Let $U$ be uniform on $S^{m-1}$, and conditional on $U$ let $(A,B)$ be uniform among pairs in $U^\perp$ with $\|A\|=\|B\|=R$ and $\ip{A}{B}=t^2/4=\rho R^2$ (one $O(U^\perp)$-orbit since $\dim U^\perp = m-1\ge 3$). Both
\[
(X_+,Y_-)=\left(A+\frac{t}{2}U,\; B-\frac{t}{2}U\right)
\qquad\text{and}\qquad
(X_-,Y_+)=\left(A-\frac{t}{2}U,\; B+\frac{t}{2}U\right)
\]
are unit orthonormal pairs with $X_+ + Y_- = A+B = X_- + Y_+$, and each is a uniform ordered orthonormal pair by $O(m)$-invariance. Put
\[
F_U(A)=h\!\left(A+\frac{t}{2}U\right)-h\!\left(A-\frac{t}{2}U\right),
\qquad
G_U(B)=b_0\!\left(B+\frac{t}{2}U\right)-b_0\!\left(B-\frac{t}{2}U\right)
\]
on $RS(U^\perp)=\{x\in U^\perp:\|x\|=R\}$. Subtracting the equations at $(X_+,Y_-)$ and $(X_-,Y_+)$ shows that $\delta(U)=\Prb[F_U(A)\neq G_U(B)\mid U]$ satisfies
\begin{equation}\label{eq:add-delta}
\E_U[\delta(U)] = \Prb[F_U(A)\neq G_U(B)] \le 2p.
\end{equation}

\emph{Step 2: Bridges in $U^\perp$.} Fix $U\in S^{m-1}$ and any $a,a'\in RS(U^\perp)$. Since $\dim U^\perp = m-1\ge 3 > \dim\mathrm{span}\{a,a'\}$, pick $c\in RS(U^\perp)$ orthogonal to $a$ and $a'$. For the orthogonal pair $(a,c)$ of length $R$, pick a unit vector $w\in U^\perp$ orthogonal to $a,c$ and set $b=\rho a+\rho c+R\sqrt{1-2\rho^2}\,w$ (real since $2\rho^2\le 2/225<1$); then $b\in RS(U^\perp)$ and $\ip{a}{b}=\ip{c}{b}=t^2/4$. Construct $b'\in RS(U^\perp)$ with $\ip{c}{b'}=\ip{a'}{b'}=t^2/4$ analogously. Acting on $(a,b,c,b',a')$ by $Q\sim\mathrm{Haar}(O(U^\perp))$, each of the four pairs $(Qa,Qb)$, $(Qc,Qb)$, $(Qc,Qb')$, $(Qa',Qb')$ has the conditional law of $(A,B)$ given $U$, with the roles $(F_U,G_U)$ aligned on every link. Hence $\Prb_Q[F_U(Qa)\neq F_U(Qa')]\le 4\delta(U)$ for every fixed $(a,a')$. Integrating over independent uniform $A,A'\in RS(U^\perp)$ (whose joint law is $O(U^\perp)$-invariant) by Fubini's theorem gives
\begin{equation}\label{eq:add-two-sample}
\Prb[F_U(A)\neq F_U(A')\mid U] \le 4\delta(U).
\end{equation}

\emph{Step 3: Odd modal increments.} Let $\pi_U(\alpha)=\Prb[F_U(A)=\alpha\mid U]$ ($\alpha\in\F_7$). Drawing $Z\sim\mathcal{N}(0,I_m)$, the projection $Z_U^\perp = Z-\ip{Z}{U}U$ is a.s.\ nonzero and $RZ_U^\perp/\|Z_U^\perp\|$ is uniform on $RS(U^\perp)$, so $U\mapsto\pi_U(\alpha)$ is Borel by Tonelli's theorem. Since $F_{-U}(A)=-F_U(A)$, $\pi_{-U}(\alpha)=\pi_U(-\alpha)$. On the Borel hemisphere $H_+$ of unit vectors with positive first nonzero coordinate, define $d_t(U)\in\F_7$ as the first maximizer of $\pi_U$; on $-H_+$, set $d_t(U)=-d_t(-U)$. Then $d_t\colon S^{m-1}\to\F_7$ is Borel, odd ($d_t(-U)=-d_t(U)$), and modal everywhere. By \eqref{eq:add-two-sample},
\[
\Prb[F_U(A)\neq d_t(U)\mid U] = 1 - \max_\alpha \pi_U(\alpha) \le 1 - \sum_\alpha \pi_U(\alpha)^2 = \Prb[F_U(A)\neq F_U(A')\mid U] \le 4\delta(U).
\]
Averaging over $U$ via \eqref{eq:add-delta} yields $\Prb[F_U(A)\neq d_t(U)]\le 8p =: r$. Writing $d(tU):=d_t(U)$ for $0<t\le 1/2$ and $U\in S^{m-1}$ (so $d(-v)=-d(v)$), the pair $(x,x')=(A-\frac{t}{2}U,\,A+\frac{t}{2}U)$ is a uniformly rotated chord of length $t$ with $x'-x=tU$, so for every $t\in(0,1/2]$ and uniformly rotated chord $(x,x')$ of length $t$,
\begin{equation}\label{eq:add-chord}
\Prb[h(x')-h(x) \neq d(x'-x)] \le r = 8p.
\end{equation}

\emph{Step 4: Orthogonal addition.} Let $a,b>0$ with $c=\sqrt{a^2+b^2}\le 1/2$. Rotate uniformly a triple $(U,V,W)$ where $(U,V)$ is orthonormal and $W\perp U,V$ has $\|W\|=\sqrt{1-c^2/4}$ ($m\ge 4$). The three unit points
\[
P_0=W-\frac{aU+bV}{2}, \qquad P_1=W+\frac{aU-bV}{2}, \qquad P_2=W+\frac{aU+bV}{2}
\]
have chords $P_1-P_0=aU$, $P_2-P_1=bV$, and $P_2-P_0=aU+bV$ of lengths $a,b,c\le 1/2$. Applying \eqref{eq:add-chord} to each chord and telescoping gives
\begin{equation}\label{eq:add-orth}
\Prb[d(aU+bV) \neq d(aU) + d(bV)] \le 3r.
\end{equation}

\emph{Step 5: Parallel addition.} For $a,b>0$ with $a+b\le 1/2$ and a uniform orthonormal pair $(U,V)$, write $(a+b)U = w_1+w_2$ where $w_1=aU+\sqrt{ab}\,V$ and $w_2=bU-\sqrt{ab}\,V$. Then $\ip{w_1}{w_2}=0$, $\|w_1\|^2=a(a+b)$, $\|w_2\|^2=b(a+b)$, and $\|w_1\|^2+\|w_2\|^2=(a+b)^2\le 1/4$. Both $(w_1/\|w_1\|,w_2/\|w_2\|)$ and $(U,-V)$ are uniform orthonormal pairs. Three uses of \eqref{eq:add-orth} (on $(w_1,w_2)$, $(aU,\sqrt{ab}\,V)$, $(bU,-\sqrt{ab}\,V)$) and exact oddness $d(-\sqrt{ab}\,V)=-d(\sqrt{ab}\,V)$ yield
\begin{equation}\label{eq:add-par}
\Prb[d((a+b)U) \neq d(aU) + d(bU)] \le 9r.
\end{equation}

\emph{Step 6: Chords of length $1/2$.} Six uses of \eqref{eq:add-par} with $a=k/14$, $b=1/14$ ($k=1,\dots,6$) give $\Prb[d(U/2)\neq 0] = \Prb[d(U/2)\neq 7\,d(U/14)]\le 54r$. Combining with \eqref{eq:add-chord} at $t=1/2$, any uniformly rotated chord $(x,x')$ of length $1/2$ (inner product $7/8$) satisfies $\Prb[h(x)\neq h(x')]\le 55r$.

\emph{Step 7: Bridging an orthonormal pair.} Let $e_1,e_2$ be orthogonal unit vectors in $\R^m$, $u=(e_1+e_2)/\sqrt 2$, and $e_3\perp e_1,e_2$ a unit vector ($m\ge 4$). Set $\alpha=\frac{7/8}{1+1/\sqrt 2}$ and $w_1=\alpha(e_1+u)+\beta e_3$ with $\beta=\sqrt{1-\frac{2(7/8)^2}{1+1/\sqrt 2}}$ (real since $2(7/8)^2=1+17/32<1+1/\sqrt 2$, as $(17/32)^2=289/1024<1/2$). Then $\|w_1\|=1$ and $\ip{e_1}{w_1}=\ip{w_1}{u}=7/8$; symmetrically construct $w_2\in S^{m-1}$ with $\ip{u}{w_2}=\ip{w_2}{e_2}=7/8$. Rotating $(e_1,w_1,u,w_2,e_2)$ by Haar $O\in O(m)$ joins the uniform orthonormal pair $(Oe_1,Oe_2)$ by four chords of inner product $7/8$, giving $D\le 4\cdot 55r = 1760\,p$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:sphere}\textup{(b)}}{Theorem 4.1(b)}}\label{sec:sphere-proof}

Fix $N=2^{32}$, $n=n_0=3N$, and $d\ge n$. Replacing $f$ by an a.e.-equal Borel function preserves $T_f(v)$ almost surely (each $x_e(v)$ is uniform on $S^{d-1}$), so assume $f$ is Borel. Suppose for contradiction that
\begin{equation}\label{eq:contra-hyp}
\Prb_{v\sim\mathrm{Haar}(\St(n,d))}[T_f(v)\notin Q_n] \le 10^{-4}.
\end{equation}
Let $S=\{v\in\St(n,d):T_f(v)\in Q_n\}$. Fix an ordering of $\F_7^n\setminus\{0\}$, and on $S$ let $s(v)$ be the first witness for \eqref{eq:qn-rule} (Borel since $T_f$ takes finitely many values). Put $K=4096=2^{12}$.

\begin{lemma}[Step 1: Sparse witnesses]\label[lemma]{lem:sparse}
$\Prb[v\in S \text{ and } |\supp(s(v))| < K] < 2^{-60}$.
\end{lemma}

\begin{proof}
Fix $s\in\F_7^n\setminus\{0\}$. Let $H$ be the $N\times N$ Walsh--Hadamard matrix ($HH^\top = N I_N$), repeat each column three times to get $N$ pairwise orthogonal rows $w^{(1)},\dots,w^{(N)}\in E_n$, and multiply columns by a uniform sign mask $\sigma\in\{\pm 1\}^{3N}$ to form pairwise orthogonal rows $e^{(a)}=(w^{(a)}_i\sigma_i)_{i=1}^{3N}$. For each $a\in[N]$, flipping $\sigma_{i_0}$ at one $i_0\in\supp(s)$ shifts $s\cdot e^{(a)}$ by $\pm 2s_{i_0}w^{(a)}_{i_0}\neq 0\pmod 7$, so $\Prb_\sigma[s\cdot e^{(a)}\neq 0]\ge 1/2$. Hence the expected number of rows with $s\cdot e^{(a)}\neq 0$ is at least $N/2$. Fix a mask $\sigma$ attaining this and relabel the rows so that $s\cdot e^{(a)}\neq 0$ for $a=1,\dots,N/2$.

On the event $E_s\subseteq S$ that $T_f(v)$ is witnessed by $s$, we have $f(x_{e^{(a)}}(v))=\chi(s\cdot e^{(a)})$ and $f(x_{-e^{(a)}}(v))=-\chi(s\cdot e^{(a)})$ for all $a\le N/2$. The reflections $R_a=I_n-\frac{2}{n}e^{(a)}(e^{(a)})^\top\in O(n)$ commute because the $e^{(a)}$ are pairwise orthogonal. For $\eta\in\{0,1\}^{N/2}$ put $R_\eta=\prod_{a} R_a^{\eta_a}\in O(n)$. Since $R_a e^{(a)}=-e^{(a)}$ and $R_a e^{(b)}=e^{(b)}$ for $b\neq a$, we have $x_{\pm e^{(b)}}(vR_\eta)=x_{\pm(-1)^{\eta_b}e^{(b)}}(v)$. If $v$ and $vR_\eta$ both lay in $E_s$ with $\eta_b=1$, then $f(x_{e^{(b)}}(vR_\eta))=f(x_{-e^{(b)}}(v))=-\chi(s\cdot e^{(b)})$ would have to equal $\chi(s\cdot e^{(b)})\neq 0$. Hence the $2^{N/2}$ sets $E_sR_\eta$ are pairwise disjoint, and they are equiprobable by right-$O(n)$-invariance, so $\Prb[E_s]\le 2^{-N/2}$. Summing over the at most $(K+1)(7n)^K$ nonzero $s$ of support $<K$, since $K+1<2^{13}$ and $7n=21\cdot 2^{32}<2^{37}$,
\[
\Prb[v\in S,\; |\supp(s(v))|<K] < 2^{13 + 37\cdot 2^{12} - 2^{31}} < 2^{-60}. \qedhere
\]
\end{proof}

Next, independently of $v$, sample: (i)~a uniform bijection $\phi\colon[n]\to[3]\times[N]$ (three ordered blocks); (ii)~independent uniform signs $\sigma\in\{\pm 1\}^n$; and (iii)~independent uniform permutations $\tau_1,\tau_2,\tau_3$ of $[N]$. Let $r^{(B)}_i\in\{\pm 1\}^N$ ($B\in[3]$, $i\in[N]$) be the masked Walsh row $(r^{(B)}_i)_b = H_{\tau_B(i),b}\,\sigma_{\phi^{-1}(B,b)}$, and set
\[
X_i = N^{-1/2}\sum_{b=1}^N (r^{(1)}_i)_b v_{\phi^{-1}(1,b)},\;\;
Y_j = N^{-1/2}\sum_{b=1}^N (r^{(2)}_j)_b v_{\phi^{-1}(2,b)},\;\;
Z_k = N^{-1/2}\sum_{b=1}^N (r^{(3)}_k)_b v_{\phi^{-1}(3,b)}.
\]

\begin{lemma}[Step 2: Block frame]\label[lemma]{lem:blocks}
The $n$-tuple $(X_1,\dots,X_N,Y_1,\dots,Y_N,Z_1,\dots,Z_N)$ is a Haar $n$-frame in $\St(n,d)$ independent of $(\phi,\sigma,\tau_1,\tau_2,\tau_3)$. On $S$, putting $\alpha_i=\sum_b (r^{(1)}_i)_b s(v)_{\phi^{-1}(1,b)}$, $\beta_j=\sum_b (r^{(2)}_j)_b s(v)_{\phi^{-1}(2,b)}$, $\gamma_k=\sum_b (r^{(3)}_k)_b s(v)_{\phi^{-1}(3,b)}$ in $\F_7$, we have for all $i,j,k\in[N]$:
\begin{equation}\label{eq:block-table}
f\!\left(\frac{X_i+Y_j+Z_k}{\sqrt 3}\right) = \chi(\alpha_i+\beta_j+\gamma_k)
\qquad \text{whenever } \alpha_i+\beta_j+\gamma_k\neq 0.
\end{equation}
\end{lemma}

\begin{proof}
For every fixed $(\phi,\sigma,\tau)$, $(X,Y,Z)=vO$ for a deterministic $O\in O(n)$, so right-$O(n)$-invariance gives the Haar law independent of $(\phi,\sigma,\tau)$. Concatenating $r^{(1)}_i,r^{(2)}_j,r^{(3)}_k$ along $\phi$ gives $e(i,j,k)\in E_n$ with $x_{e(i,j,k)}(v)=(X_i+Y_j+Z_k)/\sqrt 3$ and $s(v)\cdot e(i,j,k)=\alpha_i+\beta_j+\gamma_k$, yielding \eqref{eq:block-table} from \eqref{eq:qn-rule}.
\end{proof}

\begin{lemma}[Step 3: Equidistribution of residues]\label[lemma]{lem:equidist}
Let $\omega=e^{2\pi\mathrm{i}/7}$. On $S$, for $u\in\F_7^\times$, put $M^{(1)}_u=N^{-1}\sum_i \omega^{u\alpha_i}$, $M^{(2)}_u=N^{-1}\sum_j \omega^{u\beta_j}$, $M^{(3)}_u=N^{-1}\sum_k \omega^{u\gamma_k}$. Conditioned on any fixed $v\in S$ with $|\supp(s(v))|\ge K$, the probability over $(\phi,\sigma)$ that some $|M^{(B)}_u|>1/50$ \textup{(}$B\in[3]$, $u\in\F_7^\times$\textup{)} is strictly less than $1/80000$. Otherwise every $r\in\F_7$ has empirical frequency in $[1/7-1/50,\,1/7+1/50]$ in each of $\alpha,\beta,\gamma$.
\end{lemma}

\begin{proof}
Fix $v\in S$ with $|\supp(s)|\ge K$ ($s=s(v)$), $B=1$, and $u\in\F_7^\times$. Note $M^{(1)}_u = N^{-1}\sum_{a=1}^N \omega^{u\tilde\alpha_a}$ is independent of $\tau_1$, where $\tilde\alpha_a=\sum_b H_{a,b}\sigma_{\phi^{-1}(1,b)}s_{\phi^{-1}(1,b)}$. Expanding $|M^{(1)}_u|^2$, the $N$ diagonal terms contribute $1/N$. For any pair $a\neq a'$ in $[N]$, the Walsh rows $a,a'$ differ on a set $D_{a,a'}$ of size $N/2$, so $\tilde\alpha_a-\tilde\alpha_{a'} = \sum_{b\in D_{a,a'}} 2H_{a,b}\sigma_{\phi^{-1}(1,b)}s_{\phi^{-1}(1,b)}\pmod 7$. Averaging over the independent masks $\sigma$ given $\phi$ gives
\[
\E_\sigma\bigl[\omega^{u(\tilde\alpha_a-\tilde\alpha_{a'})}\mid\phi\bigr]
= \prod_{b\in D_{a,a'}} \cos\!\left(\frac{2\pi}{7}\cdot 2u s_{\phi^{-1}(1,b)}\right).
\]
Each slot $b\in D_{a,a'}$ with $s_{\phi^{-1}(1,b)}\neq 0$ contributes a factor $\cos(2\pi k/7)$ with $k\in\F_7^\times$, of modulus at most $\cos(\pi/7)$. Since $\pi/7>3/7$ and $\cos x\le 1-x^2/2+x^4/24$, we get $\cos(\pi/7)<\cos(3/7)\le 89/98 + 27/19208 < 11/12$ (as $11/12-89/98 = 5/588 > 27/19208$).

Fix $I_0\subseteq\supp(s)$ of size $K$ and let $J=|\{t\in I_0:\phi(t)\in\{1\}\times D_{a,a'}\}|$. Expose $\phi(t)$ for $t\in I_0$ one at a time. Let $J_j$ be the number of hits among the first $j$ exposed values and $\mathcal{F}_j$ the history after $j$ exposures. At each step at least $N/2-K$ target slots are still free, out of at most $3N$ free slots, so the conditional probability of a hit is at least $(N/2-K)/(3N) = 1/6 - 2^{12}/(3\cdot 2^{32}) > 1/7$. Hence $\E[(11/12)^{J_j}\mid\mathcal{F}_{j-1}]\le\bigl(1-\tfrac{1}{7}\cdot\tfrac{1}{12}\bigr)(11/12)^{J_{j-1}}=\tfrac{83}{84}(11/12)^{J_{j-1}}$. Iterating from $J_0=0$ to $J_K=J$ gives $\E_\phi[(11/12)^J]\le(83/84)^K$ and $\E_{\phi,\sigma}[|M^{(1)}_u|^2]\le 1/N + (83/84)^K$.

By Markov's inequality and a union bound over all $18$ pairs $(B,u)$, the failure probability is at most
\[
18\cdot 50^2\left(\frac{1}{N}+\left(\frac{83}{84}\right)^K\right)
= 45000\left(2^{-32} + \left(\frac{83}{84}\right)^{4096}\right) < \frac{1}{80000},
\]
since $2^{32}>4.2\cdot 10^9$ gives $45000\cdot 2^{-32} < 3/280000$, while $(83/84)^{4096}\le e^{-4096/84}<e^{-48}<2^{-48}$ gives $45000(83/84)^{4096} < 2^{-32} < 1/560000 = 1/80000 - 3/280000$. When all $|M^{(1)}_u|\le 1/50$, Fourier inversion $N^{-1}\sum_i\one\{\alpha_i=r\} = \frac{1}{7} + \frac{1}{7}\sum_{u\neq 0}\omega^{-ur}M^{(1)}_u$ bounds every empirical frequency within $\frac{6}{7}\cdot\frac{1}{50}<\frac{1}{50}$ of $1/7$.
\end{proof}

Define the \emph{good event} $G$ by: $v\in S$, $|\supp(s(v))|\ge K$, and all $18$ coefficients satisfy $|M^{(B)}_u|\le 1/50$. By \eqref{eq:contra-hyp}, \cref{lem:sparse}, and \cref{lem:equidist},
\begin{equation}\label{eq:good-prob}
\Prb[G^c] < 10^{-4} + 2^{-60} + \frac{1}{80000} < \frac{1}{8000}.
\end{equation}
Notice that $G$ depends only on $(v,\phi,\sigma)$ and not on $(\tau_1,\tau_2,\tau_3)$.

\pagebreak[3]
\begin{lemma}[Step 4: Deterministic decoder and contradiction]\label[lemma]{lem:decoder}
Hypothesis \eqref{eq:contra-hyp} contradicts \cref{lem:addition}.
\end{lemma}

\begin{proof}
Let
\[
A = (X_1,\dots,X_{N-2},\; Y_1,\dots,Y_{N-2},\; Z_1,\dots,Z_N)
\]
be the $n-4$ \emph{anchors}, let $(X_{N-1},X_N,Y_{N-1},Y_N)$ be the four \emph{held-out vectors}, and set $L=\mathrm{span}(A)^\perp\subseteq\R^d$, of dimension $m=d-n+4\ge 4$. By \cref{lem:blocks} and disintegration of Haar measure (the pointwise stabilizer of $A$ in $O(d)$ is $O(L)$), conditional on $A$ alone, $(X_{N-1},X_N,Y_{N-1},Y_N)$ is a uniform orthonormal $4$-frame in $L$. We use this conditional law given $A$ alone; it is never combined with conditioning on $G$, on $s(v)$, or on residues. The counting argument at the end of the proof conditions on $(v,\phi,\sigma)$ instead and uses only the random permutation $\tau_1$.

For any unit vector $w\in S(Z^\perp)$ ($Z^\perp=\mathrm{span}\{Z_1,\dots,Z_N\}^\perp$), define its \emph{probe string} $\xi(w)\in\{\pm 1\}^N$ by $\xi_k(w) = f((\sqrt 2\,w+Z_k)/\sqrt 3)$. For $w_{ij}=(X_i+Y_j)/\sqrt 2\in S(Z^\perp)$, $(\sqrt 2\,w_{ij}+Z_k)/\sqrt 3=(X_i+Y_j+Z_k)/\sqrt 3$. On $G$, by \eqref{eq:block-table} and \cref{lem:chi-shift}: if $\alpha_i+\beta_j=\alpha_{i'}+\beta_{j'}=t$, then $\xi(w_{ij})$ and $\xi(w_{i'j'})$ disagree only when $\gamma_k=-t$ (at most a $1/7+1/50=57/350$ fraction of $k$); if $\alpha_i+\beta_j=t$ and $\alpha_{i'}+\beta_{j'}=t+a$ ($a\neq 0$), they disagree whenever $x=t+\gamma_k$ is one of the three residues with $\chi(x)\chi(x+a)=-1$ (at least a $3(1/7-1/50)=129/350$ fraction of $k$). The threshold $2/7=100/350$ strictly separates $57/350$ from $129/350$.

Define a deterministic decoder from $A$ alone (without seeing $s$ or any residues):
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item Set $(i,j)\sim(i',j')$ on $[N-2]^2$ if $\xi(w_{ij})$ and $\xi(w_{i'j'})$ disagree on fewer than $2N/7$ probes.
\item If $\sim$ is an equivalence relation on $[N-2]^2$ with exactly seven classes $\mathcal{E}$ and there exist a \emph{bijection} $\psi\colon\mathcal{E}\to\F_7$ and maps $\ell_1,\ell_2\colon[N-2]\to\F_7$ with $\psi([(i,j)])=\ell_1(i)+\ell_2(j)$ for all $(i,j)\in[N-2]^2$, fix the first such bijection $\psi$ (in a fixed enumeration of the finitely many candidates) and one representative string $\xi_C=\xi(w_{i_C,j_C})$ per class $C\in\mathcal{E}$ (taking the lexicographically least pair in $C$). Otherwise set $\tilde g\equiv 0$.
\item When step~(2) succeeds, for each $w\in S(Z^\perp)$, define $\tilde g(w)=\psi(C)$ if $C\in\mathcal{E}$ is the unique class whose $\xi_C$ disagrees with $\xi(w)$ on fewer than $2N/7$ probes, else $\tilde g(w)=0$.
\end{enumerate}
Since the anchor strings $\{\xi(w_{ij})\}_{i,j\le N-2}$ take finitely many values and are Borel in $A$, $\tilde g(w)$ is jointly Borel in $(A,w)$.

On $G$, every residue in $\F_7$ occurs at least $(43/350)N-2>0$ times among $\alpha_1,\dots,\alpha_{N-2}$ and among $\beta_1,\dots,\beta_{N-2}$. By the separation bound, $\sim$ partitions $[N-2]^2$ into the seven shift classes $C_t=\{(i,j):\alpha_i+\beta_j=t\}$, and the true shift map satisfies step~(2), so step~(2) selects a bijection $\psi$ admitting maps $\ell_1,\ell_2$ with $\psi(C_{\alpha_i+\beta_j})=\ell_1(i)+\ell_2(j)$ on $[N-2]^2$. Write $\pi(t)=\psi(C_t)$. Whenever $\alpha_i=\alpha_{i'}$ we have $\ell_1(i)+\ell_2(j)=\pi(\alpha_i+\beta_j)=\ell_1(i')+\ell_2(j)$, so $\ell_1(i)=\bar\ell_1(\alpha_i)$ and likewise $\ell_2(j)=\bar\ell_2(\beta_j)$ for functions $\bar\ell_1,\bar\ell_2\colon\F_7\to\F_7$, defined on all of $\F_7$ because every residue occurs. Thus $\pi(r+s)=\bar\ell_1(r)+\bar\ell_2(s)$ for all $r,s\in\F_7$. Taking $s=0$, then $r=0$, then $r=s=0$ gives $\pi(r+s)-\pi(0)=(\pi(r)-\pi(0))+(\pi(s)-\pi(0))$. Because $\F_7$ has prime order and $\pi$ is bijective, $\pi(t)=ct+d_0$ for some $c\in\F_7^\times$ and $d_0\in\F_7$. Moreover, for \emph{all} $(i,j)\in[N]^2$ (held-out indices included), $\xi(w_{ij})$ disagrees with $\xi_{C_{\alpha_i+\beta_j}}$ on fewer than $2N/7$ probes and with every other representative on more than $2N/7$ probes, so on $G$:
\begin{equation}\label{eq:decoder-affine}
\tilde g\!\left(\frac{X_i+Y_j}{\sqrt 2}\right) = c(\alpha_i+\beta_j) + d_0 \qquad \forall\, i,j\in[N].
\end{equation}

Define Borel functions $g,h,b_0\colon S(L)\to\F_7$, determined by $A$ alone, by
\[
g(w)=\tilde g(w),\qquad h(x)=\tilde g\!\left(\frac{x+Y_1}{\sqrt 2}\right),\qquad b_0(y)=\tilde g\!\left(\frac{X_1+y}{\sqrt 2}\right)-\tilde g\!\left(\frac{X_1+Y_1}{\sqrt 2}\right).
\]
Set $p(A)=\Prb[h(X_N)+b_0(Y_N)\neq g((X_N+Y_N)/\sqrt 2)\mid A]$ and $D(A)=\Prb[h(X_{N-1})\neq h(X_N)\mid A]$. Given $A$, both $(X_N,Y_N)$ and $(X_{N-1},X_N)$ are uniform ordered orthonormal pairs in $L$ ($\dim L\ge 4$), so \cref{lem:addition} gives $D(A)\le 1760\,p(A)$ for every $A$, and hence $\E[D(A)]\le 1760\,\E[p(A)]$.

On $G$, \eqref{eq:decoder-affine} gives
\begin{align*}
h(X_N)+b_0(Y_N) &= \bigl(c(\alpha_N+\beta_1)+d_0\bigr) + \bigl(c(\alpha_1+\beta_N)+d_0\bigr) - \bigl(c(\alpha_1+\beta_1)+d_0\bigr) \\
&= c(\alpha_N+\beta_N)+d_0 = g\!\left(\frac{X_N+Y_N}{\sqrt 2}\right),
\end{align*}
so by \eqref{eq:good-prob}, $\E[p(A)] \le \Prb[G^c] < 1/8000$. Meanwhile, on $G$, $h(X_{N-1})\neq h(X_N)\iff \alpha_{N-1}\neq\alpha_N$. Conditioned on $(v,\phi,\sigma)$ (which determines $G$ and the residue counts $n_r$ of block~$1$), $\tau_1$ makes $(\alpha_{N-1},\alpha_N)$ the residues of a uniform ordered pair of distinct rows (the two residues may coincide), so on $G$ (where every $n_r/N\le 57/350$),
\[
\Prb[\alpha_{N-1}=\alpha_N\mid v,\phi,\sigma] = \sum_{r\in\F_7}\frac{n_r(n_r-1)}{N(N-1)} \le \sum_{r\in\F_7}\frac{n_r^2}{N^2} \le \max_{r\in\F_7}\frac{n_r}{N} \le \frac{57}{350}.
\]
Since $1-57/350 = 293/350 > 4/5$, we obtain
\[
\E[D(A)] \ge \Prb[G \text{ and } \alpha_{N-1}\neq\alpha_N] \ge \frac{293}{350}\Prb[G] > \frac{4}{5}\!\left(1-\frac{1}{8000}\right) = 0.7999,
\]
contradicting $\E[D(A)] \le 1760\,\E[p(A)] < 1760/8000 = 0.22$.
\end{proof}

\subsection{The Gaussian corollary}\label{sec:gaussian}

For $t\in[-1,1]^{E_n}$, define $\widetilde Q_n(t) = \sum_{w\in Q_n}\prod_{e\in E_n}\frac{1+w_e t_e}{2}$ (the probability that independent signs with means $t_e$ form a table in $Q_n$), and write $\widetilde Q = \widetilde Q_{n_0}$.

\begin{corollary}[Gaussian obstruction]\label[corollary]{cor:gaussian}
Let $n=n_0=3\cdot 2^{32}$, $q\ge 1$, and let $G_1,\dots,G_n$ be i.i.d.\ standard Gaussian vectors in $\R^q$, with $g_e=n^{-1/2}\sum_{i=1}^n e_i G_i$. Then for every Lebesgue-measurable $\varphi\colon\R^q\to[-1,1]$,
\[
\E\bigl[\widetilde Q\bigl((\varphi(g_e))_{e\in E_n}\bigr)\bigr] \le 1 - 10^{-4}.
\]
\end{corollary}

\begin{proof}
Each $g_e$ is a standard Gaussian vector, so changing $\varphi$ on a Lebesgue-null set changes neither side; we may assume $\varphi$ is Borel.

\emph{Step 1: Sign functions on finite unions of boxes.} Suppose $\varphi\colon\R^q\to\{\pm 1\}$ has $A=\varphi^{-1}(1)$ equal to a finite union of axis-aligned boxes (so $\partial A$ has measure zero). Let $R_1,R_2,\dots$ be i.i.d.\ $\mathcal{N}(0,I_n)$ rows on one probability space, for every $k\ge 1$ let $\Gamma_k$ be the $k\times n$ matrix with rows $R_1,\dots,R_k$, and take $G_1,\dots,G_n$ to be the columns of $\Gamma_q$. For $d\ge\max(n,q)$, $V_d=\Gamma_d(\Gamma_d^\top\Gamma_d)^{-1/2}\in\St(n,d)$ is Haar-distributed by left-$O(d)$-invariance. Color $S^{d-1}$ by $f_d(x)=\varphi(\sqrt{d}\,(x_1,\dots,x_q))$. Because $\Gamma_d^\top\Gamma_d/d\to I_n$ a.s.\ by the strong law of large numbers, the first $q$ rows of $\sqrt{d}\,V_d$, namely $\Gamma_q(\Gamma_d^\top\Gamma_d/d)^{-1/2}$, converge a.s.\ to $\Gamma_q$, whose columns are i.i.d.\ $\mathcal{N}(0,I_q)$. Hence the first $q$ coordinates of $\sqrt{d}\,x_e(V_d)$ converge a.s.\ to $g_e$. Almost surely no $g_e$ lies on $\partial A$, so $T_{f_d}(V_d)\to(\varphi(g_e))_e$ a.s. Passing to the limit in \cref{thm:sphere}(b) by bounded convergence gives $\Prb[(\varphi(g_e))_e\in Q_n]\le 1-10^{-4}$.

\emph{Step 2: General measurable sign functions.} For any measurable $\varphi\colon\R^q\to\{\pm 1\}$ and $\theta>0$, pick a finite union of boxes $A$ with $\gamma_q(A\triangle\varphi^{-1}(1))<\theta$ (where $\gamma_q$ is standard Gaussian measure). Putting $\varphi_A=2\one_A-1$, a union bound over $E_n$ gives $\Prb[\exists e:\varphi(g_e)\neq\varphi_A(g_e)]\le 2^n\theta$, so Step~1 yields $\Prb[(\varphi(g_e))_e\in Q_n]\le 1-10^{-4}+2^n\theta$; let $\theta\to 0$.

\emph{Step 3: Measurable $[-1,1]$-valued functions.} Partition $\R^q$ into cubes $C_m=\prod_{r=1}^q[m_r\theta,(m_r+1)\theta)$ ($m\in\Z^q$) and draw i.i.d.\ $U_m\sim\Unif[0,1]$ independent of $G_1,\dots,G_n$. Define $\varphi_U\colon\R^q\to\{\pm 1\}$ on each cube $C_m$ by
\[
\varphi_U(x) = \begin{cases} +1 & \text{if } 2U_m-1\le\varphi(x), \\ -1 & \text{otherwise.} \end{cases}
\]
The map $(U,x)\mapsto\varphi_U(x)$ is jointly Borel, and for every fixed $U$, $\varphi_U$ is a Borel sign function, so Step~2 bounds $\Prb_G[(\varphi_U(g_e))_e\in Q_n]\le 1-10^{-4}$. On the event $E_\theta$ that $\{g_e:e\in E_n\}$ lie in pairwise distinct cubes, conditional on $G$ the signs $(\varphi_U(g_e))_e$ are independent with means $\varphi(g_e)$, so $\E_U[\one\{(\varphi_U(g_e))_e\in Q_n\}\mid G]=\widetilde Q((\varphi(g_e))_e)$. By Fubini's theorem,
\[
\E_G\bigl[\widetilde Q\bigl((\varphi(g_e))_e\bigr)\bigr] \le 1 - 10^{-4} + \Prb[E_\theta^c].
\]
Let $d_H$ denote Hamming distance. For $e\neq e'$, $g_e-g_{e'}$ is centered Gaussian with covariance $(4d_H(e,e')/n)I_q\succeq(4/n)I_q$, even when $e'=-e$. Thus $\Prb[E_\theta^c]\to 0$ as $\theta\to 0$.
\end{proof}

\section{Almost-perfect SDP gaps}\label{sec:sdp-gap}

The discretization and the correction of second moments by degree-two Boolean characters also appear in the proof of \cite[Theorem~3.14]{GL26}. Here we round the whole sphere, since the constraints use neither negations nor constants. The uniform bound of \cref{thm:sphere}(b) lets us work in dimension $n_0$.

\begin{proof}[Proof of \cref{thm:boolean}\textup{(2)}]
Fix $n=n_0$, $M=M_0=2^n$, $d=n$, $\eps\in(0,1)$, and $\theta=\eps/M^2 < 1/\sqrt{n}$. Pick a finite $\theta$-net $Z\subset S^{n-1}$ and fix a Borel nearest-point map $\nu\colon S^{n-1}\to Z$ (breaking ties by a fixed order on $Z$), so $\|x-\nu(x)\|\le\theta$. Take $Z$ as the variable set and let $\mathcal{D}$ be the distribution on $Z^{E_n}$ sending Haar $v\in\St(n,n)=O(n)$ to $C(v)=(\nu(x_e(v)))_{e\in E_n}$. For $e\neq e'$, $e\cdot e'\le n-2$ gives $\|x_e(v)-x_{e'}(v)\|=\sqrt{2-2(e\cdot e')/n}\ge 2/\sqrt{n}>2\theta$, so every tuple $C\in\supp(\mathcal{D})$ has $M$ distinct variables.

Every assignment $a\colon Z\to\{\pm 1\}$ defines a Borel coloring $f=a\circ\nu$ of $S^{n-1}$ with $T_f(v)=a(C(v))$, so \cref{thm:sphere}(b) yields $\Prb_{C\sim\mathcal{D}}[a(C)\notin Q_n]>10^{-4}$. Since $Z$ is finite, the minimum $\mathcal{D}$-loss over all assignments is $10^{-4}+2\xi$ for some $\xi>0$.

For the basic SDP, work in $H=\R^n\oplus\R^Z\oplus\R$, with orthonormal basis $\{\one_z:z\in Z\}$ of $\R^Z$ and unit vector $v_0$ spanning the last $\R$. Set $u_z = \sqrt{1-\eps}\,z \oplus \sqrt{\eps}\,\one_z \oplus 0$ and $v_{z,\pm 1}=(v_0\pm u_z)/2$ for $z\in Z$. Then $\ip{v_0}{v_0}=1$, $\ip{v_{z,a}}{v_0}=1/2$, $\ip{v_{z,a}}{v_{z,b}}=\frac{1}{2}\delta_{ab}$, and for $z\neq z'$, $\ip{u_z}{u_{z'}}=(1-\eps)\ip{z}{z'}$ and $\ip{v_{z,a}}{v_{z',b}}=(1+ab\ip{u_z}{u_{z'}})/4$.

Fix any tuple $C=(z_e)_{e\in E_n}\in\supp(\mathcal{D})$, arising from some $v\in O(n)$. Since $\|z_e-x_e(v)\|\le\theta$ on the unit sphere, $|\ip{z_e}{z_{e'}}-(e\cdot e')/n| \le |\ip{z_e-x_e(v)}{z_{e'}}|+|\ip{x_e(v)}{z_{e'}-x_{e'}(v)}|\le 2\theta$. Define the local distribution $\mu_C$ on $\{\pm 1\}^{E_n}$ by
\[
\mu_C(x) = (1-\eps)\,\Unif(P_n)(x) + \eps\,\tau_C(x),
\qquad
\tau_C(x) = 2^{-M}\!\left(1 + \sum_{\{e,e'\}\in\binom{E_n}{2}} \lambda_{ee'}x_e x_{e'}\right),
\]
where $\lambda_{ee'}=\frac{1-\eps}{\eps}(\ip{z_e}{z_{e'}}-(e\cdot e')/n)$. Since $\sum_{\{e,e'\}}|\lambda_{ee'}|\le\binom{M}{2}\frac{1-\eps}{\eps}\cdot 2\theta = M(M-1)(1-\eps)/M^2 < 1$, we have $\tau_C\ge 0$ and $\sum_x\tau_C(x)=1$. Under $\Unif(P_n)$, $\E[x_e]=0$ and $\E[x_e x_{e'}]=(e\cdot e')/n$; under $\tau_C$, $\E[x_e]=0$ and $\E[x_e x_{e'}]=\lambda_{ee'}$ ($e\neq e'$). Hence under $\mu_C$, $\E[x_e]=0$ (giving $\Prb[x_e=a]=1/2=\ip{v_{z_e,a}}{v_0}$) and $\E[x_e x_{e'}]=(1-\eps)\ip{z_e}{z_{e'}}=\ip{u_{z_e}}{u_{z_{e'}}}$ for $e\neq e'$ (giving $\Prb[x_e=a,x_{e'}=b]=(1+ab\ip{u_{z_e}}{u_{z_{e'}}})/4=\ip{v_{z_e,a}}{v_{z_{e'},b}}$), while $\Prb[x_e=a,x_e=b]=\frac{1}{2}\delta_{ab}=\ip{v_{z_e,a}}{v_{z_e,b}}$. The error on $C$ is $1-\mu_C(P_n)\le\eps$.

Finally, let $L=|\supp(\mathcal{D})|$ and pick an integer $W>L/\xi$. Set $k_C=\lfloor W\mathcal{D}(C)\rfloor$ and increment by $1$ on the $W-\sum_C k_C$ tuples with largest fractional parts so that $\sum_C k_C=W$. Let $\Phi_\eps$ be the unweighted instance with $k_C$ copies of each $C\in\supp(\mathcal{D})$. Every constraint of $\Phi_\eps$ has $M_0$ distinct variables and SDP error at most $\eps$ (so $\sdp(\Phi_\eps)\ge 1-\eps$). The total variation distance to $\mathcal{D}$ is at most $L/(2W)<\xi/2<\xi$, so every assignment violates more than a $10^{-4}+\xi$ fraction of the constraints of $\Phi_\eps$, giving $\val_Q(\Phi_\eps)<1-10^{-4}$.
\end{proof}

\section{Hardness from Unique Games}\label{sec:hardness}

We prove \cref{thm:boolean}(3) from \cref{hyp:ug} and \cref{cor:gaussian}, and then deduce \cref{cor:norobust}. The PCSP extension of Raghavendra's transfer \cite{Rag08} invoked in \cite{BGS25,BCGPZ26} would also yield a gap of this kind from \cref{thm:boolean}(2); we give the reduction directly, with explicit constants.

\subsection{Fourier analysis and hypercontractivity}

For $f\colon\{\pm 1\}^q\to\R$, write its Fourier expansion, noise operator $T_\rho$ (where $y\sim_\rho x$ flips each bit independently with probability $(1-\rho)/2$), and degree-$\le D$ influence as
\begin{align*}
f(x) &= \sum_{S\subseteq[q]} \widehat f(S)\prod_{j\in S} x_j,
&
T_\rho f(x) &= \E_{y\sim_\rho x}[f(y)] = \sum_{S\subseteq[q]} \rho^{|S|}\widehat f(S)\prod_{j\in S} x_j,
\end{align*}
and $\Inf_j^{\le D}(f) = \sum_{S\ni j,\,|S|\le D} \widehat f(S)^2$. If $|f|\le 1$, Parseval gives
\begin{equation}\label{eq:inf-sum}
\sum_{j=1}^q \Inf_j^{\le D}(f) = \sum_{|S|\le D} |S|\,\widehat f(S)^2 \le D\,\|f\|_2^2 \le D.
\end{equation}
We use the standard $(2,4)$-hypercontractivity inequality for multilinear polynomials \cite{OD14,MOO10}:

\begin{lemma}\label[lemma]{lem:hyper}
Let $Y_1,\dots,Y_r$ be independent symmetric real random variables with $\E[Y_k^2]=1$ and $\E[Y_k^4]\le 3$. Every multilinear polynomial $b(Y)=\sum_{|S|\le d} c_S\prod_{k\in S}Y_k$ of degree at most $d$ satisfies $\|b\|_4^2 \le \sum_S 3^{|S|}c_S^2$, and hence $\|b\|_4\le 3^{d/2}\|b\|_2$.
\end{lemma}

\begin{proof}
Induct on $r$ ($r=0$ is trivial). Write $b=u+Y_r v$ with $u,v$ depending only on $Y_1,\dots,Y_{r-1}$. Then $\E_{Y_r}[(u+Y_r v)^4] = u^4 + 6u^2v^2 + \E[Y_r^4]v^4 \le (u^2+3v^2)^2$. Taking $L^2$-norms over $Y_1,\dots,Y_{r-1}$ and using Minkowski's inequality gives $\|b\|_4^2 \le \|u^2+3v^2\|_2 \le \|u\|_4^2 + 3\|v\|_4^2$, and the induction hypothesis completes the proof.
\end{proof}

\subsection{The long-code test and invariance bound}

Fix $n=n_0$, $M=M_0=2^n$, $(P,Q)=(P_{n_0},Q_{n_0})$, $\eta=1/40000$ (so $4\eta=10^{-4}$), and $\eps\in(0,1)$. Choose the following constants in this order; all depend only on $\eps$.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em,itemsep=1pt]
\item Rational $\rho\in(0,1)$ and $\zeta\in(0,1/2)$ with $M(\zeta+(1-\rho)/2)<\eps/4$.
\item Integer $D\ge 1$ with $M\rho^{D+1}\le\eta/3$.
\item Set $h=\eta/(3M)$ and $\clip(t)=\max(-1,\min(1,t))$. Convolving $\clip$ with a nonnegative $C^\infty$ probability density supported on $[-h,h]$ yields a $C^\infty$ function $\psi\colon\R\to[-1,1]$ with $|\psi(t)-\clip(t)|\le h$ everywhere and bounded derivatives $K_\psi = \max(1,\|\psi'\|_\infty,\|\psi''\|_\infty,\|\psi'''\|_\infty)$ depending only on $h$.
\item $\tau\in(0,1)$ small enough that
\begin{equation}\label{eq:tau-choice}
\frac{1}{2} K_\psi^3 M^3 3^{3D/2} D\sqrt{\tau} \le \frac{\eta}{3}.
\end{equation}
\item Rational $\delta\in(0,1/2)$ with $\delta<\tau^2/(8D)$.
\item The alphabet size $q\ge 1$ and the deterministic polynomial-time reduction from 3SAT to bipartite Unique Games over $[q]$ given by \cref{hyp:ug} for $(\zeta,\delta)$.
\end{enumerate}

Given a bipartite Unique Games instance $G=(L,R,E,\{\pi_{uv}\})$ over $[q]$, write $(\pi\cdot x)_{\pi(j)}=x_j$ for the action of a bijection $\pi$ of $[q]$ on $x\in\{\pm 1\}^q$. Take $V=R\times\{\pm 1\}^q$ as the PCSP variable set, so that an assignment is a family $\{F_v\colon\{\pm 1\}^q\to\{\pm 1\}\}_{v\in R}$. Following \cite{KKMO07,Rag08}, define a probability distribution $\mathcal{T}(G)$ on constraints (the \emph{test}) as follows. Pick a uniform edge of $G$ and let $u\in L$ be its left endpoint. Sample $q$ independent columns uniformly from $P$ to form an $M\times q$ matrix $X$ with rows $X_e\in\{\pm 1\}^q$ ($e\in E_n$). Independently for each $e\in E_n$, pick a uniform edge $(u,v_e)$ at $u$, write $\pi_e=\pi_{uv_e}$, and draw $Y_e\sim_\rho X_e$. Output the constraint $((v_e,\pi_e\cdot Y_e))_{e\in E_n}$. An assignment \emph{strongly} (\emph{weakly}) \emph{satisfies $\mathcal{T}(G)$ with probability $p$} if its values on a random constraint lie in $P$ (in $Q$) with probability $p$.

\begin{lemma}[Completeness]\label[lemma]{lem:ug-comp}
If $\val(G)\ge 1-\zeta$, some assignment strongly satisfies $\mathcal{T}(G)$ with probability at least $1-\eps/4$.
\end{lemma}

\begin{proof}
Let $a\colon L\cup R\to[q]$ satisfy at least a $1-\zeta$ fraction of the edges and set $F_v(y)=y_{a(v)}$. For each $e\in E_n$, the edge $(u,v_e)$ is marginally uniform in $E$, so $a(v_e)\neq\pi_e(a(u))$ has probability at most $\zeta$, and bit $a(u)$ of $X_e$ is flipped in $Y_e$ with probability $(1-\rho)/2$. If neither happens, $F_{v_e}(\pi_e\cdot Y_e)=(\pi_e\cdot Y_e)_{\pi_e(a(u))}=(Y_e)_{a(u)}=X_{e,a(u)}$. If neither happens for any $e$, the $M$ answers form column $a(u)$ of $X$, which lies in $P$. A union bound over $E_n$ bounds the strong violation probability by $M(\zeta+(1-\rho)/2)<\eps/4$.
\end{proof}

For any assignment $\{F_v\}_{v\in R}$ and any $u\in L$ with $\deg(u)>0$, define $f_u(x)=\E_{v}[F_v(\pi_{uv}\cdot x)]$, where $(u,v)$ is a uniform edge at $u$. Conditional on $(u,X)$, the $M$ queried answers are independent with means $T_\rho f_u(X_e)$: the edges and the noise are drawn independently for each row, and we condition only on $(u,X)$, never on whether two queries coincide. So the conditional weak acceptance probability given $u$ equals $\E_X[\widetilde Q((T_\rho f_u(X_e))_{e\in E_n})]$.

\begin{lemma}[Invariance bound]\label[lemma]{lem:invariance}
If $\deg(u)>0$ and $\Inf_j^{\le D}(f_u)\le\tau$ for all $j\in[q]$, then $\E_X[\widetilde Q((T_\rho f_u(X_e))_e)] \le 1-3\eta$.
\end{lemma}

\begin{proof}
Let $p(x)=\sum_{|S|\le D}\rho^{|S|}\widehat f_u(S)\prod_{j\in S}x_j$ be the degree-$\le D$ truncation of $T_\rho f_u$. For any distinct $e_1,\dots,e_k\in E_n$ and $t\in[-1,1]^{E_n}$,
\[
\bigl|\partial_{e_1}\cdots\partial_{e_k}\widetilde Q(t)\bigr|
\le 2^{-k}\sum_{w\in\{\pm 1\}^{E_n}}\prod_{e\notin\{e_1,\dots,e_k\}}\frac{1+w_e t_e}{2} = 1,
\]
and repeated partial derivatives vanish by multilinearity. Hence $|\widetilde Q(s)-\widetilde Q(t)|\le\sum_e|s_e-t_e|$ on $[-1,1]^{E_n}$.

Each row $X_e$ is uniform on $\{\pm 1\}^q$, and $|\clip(p(X_e))-T_\rho f_u(X_e)|\le |p(X_e)-T_\rho f_u(X_e)|$, so Cauchy--Schwarz and Parseval give $\E[|\clip(p(X_e))-T_\rho f_u(X_e)|]\le \|p-T_\rho f_u\|_2 \le \rho^{D+1}\|f_u\|_2 \le \rho^{D+1}$. Summing over $e\in E_n$ and then replacing $\clip$ by $\psi$ (within $h=\eta/(3M)$) yields
\begin{equation}\label{eq:inv-trunc-smooth}
\bigl|\E[\widetilde Q((T_\rho f_u(X_e))_e)] - \E[\widetilde Q((\psi(p(X_e)))_e)]\bigr| \le M\rho^{D+1} + Mh \le \frac{2\eta}{3}.
\end{equation}

Put $H(t)=\widetilde Q((\psi(t_e))_{e\in E_n})$ on $\R^{E_n}$. By the chain rule and $\partial_e^2\widetilde Q=0$, every third partial derivative of $H$ satisfies $|\partial_{e_1}\partial_{e_2}\partial_{e_3}H(t)|\le K_\psi^3$. Let $G_1,\dots,G_n$ be i.i.d.\ $\mathcal{N}(0,I_q)$ independent of $X$, and form the $M\times q$ matrix $g$ with rows $g_e=n^{-1/2}\sum_{i=1}^n e_i G_i$. Its columns are independent centered Gaussians with $\E[g_{e,j}]=0=\E[X_{e,j}]$ and $\E[g_{e,j}g_{e',j}]=(e\cdot e')/n=\E[X_{e,j}X_{e',j}]$. Let $Z^{(j)}$ ($0\le j\le q$) be the hybrid matrix with columns $1,\dots,j$ from $g$ and $j+1,\dots,q$ from $X$.

Fix $j\in[q]$. Conditional on all columns other than $j$, $p$ evaluated on row $e$ of $Z^{(j-1)}$ (resp.\ $Z^{(j)}$) is $A_e+B_e\Delta_e$, where the column $\Delta=X_{\cdot,j}$ (resp.\ $\Delta=g_{\cdot,j}$) is independent of $(A,B)$, and $B_e$ is a multilinear polynomial of degree $\le D-1$ in the other $q-1$ entries of row $e$. Write $B\odot\Delta=(B_e\Delta_e)_{e\in E_n}$. Expanding $H(A+B\odot\Delta)$ to order $2$ around $A$, the $0$-th, $1$-st, and $2$-nd order terms have identical expectations for $X_{\cdot,j}$ and $g_{\cdot,j}$, and Taylor's remainder satisfies
\[
|R(A,B,\Delta)| \le \frac{K_\psi^3}{6}\left(\sum_{e\in E_n}|B_e\Delta_e|\right)^3 \le \frac{K_\psi^3 M^2}{6}\sum_{e\in E_n}|B_e|^3|\Delta_e|^3.
\]
Using $\E[|X_{e,j}|^3]=1$ and $\E[|g_{e,j}|^3]=\sqrt{8/\pi}<2$ gives
\[
\bigl|\E[H((p(Z^{(j-1)}_e))_e)] - \E[H((p(Z^{(j)}_e))_e)]\bigr|
\le \frac{K_\psi^3 M^2}{2}\sum_{e\in E_n}\E[|B_e|^3].
\]
For each $e$, the remaining $q-1$ entries of row $e$ are independent symmetric variables of variance $1$ and fourth moment $\le 3$, with $\|B_e\|_2^2 = \sum_{S\ni j,\,|S|\le D}\rho^{2|S|}\widehat f_u(S)^2 \le \Inf_j^{\le D}(f_u)$. By \cref{lem:hyper}, $\E[|B_e|^3]\le \|B_e\|_4^3 \le 3^{3D/2}\|B_e\|_2^3 \le 3^{3D/2}\Inf_j^{\le D}(f_u)^{3/2}$. Summing over $e\in E_n$ and $j\in[q]$, and using $\Inf_j^{\le D}(f_u)\le\tau$, \eqref{eq:inf-sum}, and \eqref{eq:tau-choice},
\[
\bigl|\E[H((p(X_e))_e)] - \E[H((p(g_e))_e)]\bigr|
\le \frac{1}{2}K_\psi^3 M^3 3^{3D/2}\sqrt{\tau}\sum_{j=1}^q \Inf_j^{\le D}(f_u)
\le \frac{1}{2}K_\psi^3 M^3 3^{3D/2} D\sqrt{\tau} \le \frac{\eta}{3}.
\]
Finally, \cref{cor:gaussian} applied to $\varphi=\psi\circ p$ gives $\E[H((p(g_e))_e)]\le 1-10^{-4}=1-4\eta$. Combining with \eqref{eq:inv-trunc-smooth} yields $\E[\widetilde Q((T_\rho f_u(X_e))_e)] \le 1-3\eta$.
\end{proof}

\begin{lemma}[Soundness]\label[lemma]{lem:ug-sound}
If $\val(G)\le\delta$, then every assignment weakly satisfies $\mathcal{T}(G)$ with probability at most $1-\eta$.
\end{lemma}

\begin{proof}
Suppose an assignment $\{F_v\}$ achieves weak acceptance $>1-\eta$. Let $\mu_L(u)=\deg(u)/|E|$ and $U_{\mathrm{inf}}=\{u\in L:\deg(u)>0,\;\exists j\in[q],\,\Inf_j^{\le D}(f_u)>\tau\}$. By \cref{lem:invariance}, $1-\eta < \mu_L(U_{\mathrm{inf}}) + (1-\mu_L(U_{\mathrm{inf}}))(1-3\eta)$, so $\mu_L(U_{\mathrm{inf}})>2/3>1/2$.

For $u\in U_{\mathrm{inf}}$, pick $a(u)\in[q]$ with $\Inf_{a(u)}^{\le D}(f_u)>\tau$ (arbitrary on $L\setminus U_{\mathrm{inf}}$). For $v\in R$, let $L_v=\{k\in[q]:\Inf_k^{\le D}(F_v)\ge\tau/2\}$ (so $|L_v|\le 2D/\tau$ by \eqref{eq:inf-sum}), and sample $a(v)\sim\Unif(L_v)$ if $L_v\neq\emptyset$ (arbitrary otherwise). The function $F^{uv}(x)=F_v(\pi_{uv}\cdot x)$ has Fourier coefficients $\widehat{F^{uv}}(S)=\widehat{F_v}(\pi_{uv}(S))$, and $f_u$ is the average of the $F^{uv}$ over the edges at $u$. By Jensen's inequality, for every $u\in U_{\mathrm{inf}}$ and a uniform edge $(u,v)$ at $u$,
\[
\tau < \Inf_{a(u)}^{\le D}(f_u) \le \E_{v}\bigl[\Inf_{\pi_{uv}(a(u))}^{\le D}(F_v)\bigr] \le \frac{\tau}{2} + \Prb_{v}[\pi_{uv}(a(u))\in L_v],
\]
using $\Inf_k^{\le D}(F_v)\le 1$. Thus $\Prb_{v}[\pi_{uv}(a(u))\in L_v]>\tau/2$, and on this event $a(v)=\pi_{uv}(a(u))$ with probability at least $1/|L_v|\ge\tau/(2D)$ over the choice of $a(v)$. The left endpoint of a uniform edge of $G$ has law $\mu_L$, so the expected fraction of edges satisfied by $a$ is greater than $\frac{1}{2}\cdot\frac{\tau}{2}\cdot\frac{\tau}{2D}=\frac{\tau^2}{8D}>\delta$, and some labeling satisfies more than a $\delta$ fraction, contradicting $\val(G)\le\delta$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:boolean}\textup{(3)} and \cref{cor:norobust}}{Theorem 1.1(3) and Corollary 1.2}}

\begin{proof}[Proof of \cref{thm:boolean}\textup{(3)}]
Fix $\eps\in(0,1)$ and the constants $\rho,\zeta,D,h,\tau,\delta,q$ above. Given a 3SAT formula $\varphi$, apply the reduction of \cref{hyp:ug} to obtain $G=(L,R,E,\{\pi_{uv}\})$. Since $M$ and $q$ are constants, the support $S_{\mathrm{supp}}\subseteq V^{E_n}$ of $\mathcal{T}(G)$ has polynomial size $L_{\mathrm{supp}}\le (|R|2^q)^M$, and the exact rational probability of each $C=((v_e,y_e))_{e\in E_n}$ is computable in polynomial time via
\[
w(C) = \sum_{\substack{u\in L\\\deg(u)>0}} \frac{\deg(u)}{|E|}\cdot\frac{1}{(2n)^q}\sum_{X\in P^q}\prod_{e\in E_n} p_{u,X,e}(v_e,y_e),
\]
where $p_{u,X,e}(v,y)=0$ if $(u,v)\notin E$ and otherwise $p_{u,X,e}(v,y)=\frac{1}{\deg(u)}(\frac{1+\rho}{2})^{q-k}(\frac{1-\rho}{2})^{k}$, with $k$ the Hamming distance between $\pi_{uv}\cdot X_e$ and $y$.

Fix a rational $0<\theta_0\le\min(\eps,\eta)/8$ and put $W=\lceil L_{\mathrm{supp}}/\theta_0\rceil$ (polynomial in $|G|$). Set $k_C=\lfloor W w(C)\rfloor$ and increment by $1$ on the $W-\sum_C k_C$ tuples with largest fractional parts, breaking ties lexicographically, to obtain an unweighted list $\Phi$ of $W$ constraints at total variation distance $\le L_{\mathrm{supp}}/(2W)<\min(\eps,\eta)/8$ from $\mathcal{T}(G)$. If $\varphi$ is satisfiable, \cref{lem:ug-comp} gives $\val_P(\Phi)\ge 1-\eps/4-\eps/8>1-\eps$. If $\varphi$ is unsatisfiable, \cref{lem:ug-sound} gives $\val_Q(\Phi)\le 1-\eta+\eta/8=1-7\eta/8=1-7/320000<1-2\cdot 10^{-5}$. These bounds hold for every $\eps\in(0,1)$. For $\eps<2\cdot 10^{-5}$ the two cases are disjoint, and $\varphi\mapsto\Phi$ is a polynomial-time reduction from 3SAT to the promise problem of \cref{thm:boolean}(3).
\end{proof}

\begin{proof}[Proof of \cref{cor:norobust}]
Apply \cref{lem:gap-to-robust} with $\gamma=2\cdot 10^{-5}$ and \cref{thm:boolean}(3), and with $\gamma=2\cdot 10^{-5}\kappa_0$ and \cref{thm:twelve}(3), which is proved in \cref{sec:twelve}. Both templates are decided by the basic SDP and by a fixed level of Sherali--Adams by \cref{thm:boolean}(1) and \cref{thm:twelve}(1), which gives the last assertion.
\end{proof}

\section{The twelve-ary template}\label{sec:twelve}

\begin{definition}[Twelve-ary template]\label[definition]{def:twelve}
The template $(P_\star,Q_\star)$ has one arity-$12$ predicate pair over strong domain $D_1=\{0,1,-1\}$ and weak domain $D_2=\F_7$, with inclusion homomorphism.

\emph{Strong relation $P_\star$.} For $(a,b,c)\in\{0,1,-1\}^3$ with at most one nonzero entry, set positions $1$--$11$ to $(a,b,c,a+b,a-b,b+c,b-c,c+a,c-a,a+b+c,a-b-c)$ and position $12$ to $t=a+b+c$ if $(a,b,c)\neq (0,0,0)$ and to either $\pm 1$ if $(a,b,c)=(0,0,0)$. This gives the $8$ tuples in \cref{tab:p12}.

\emph{Weak relation $Q_\star$.} A tuple $(y_1,\dots,y_{12})\in\F_7^{12}$ lies in $Q_\star$ iff $y_{12}\neq 0$ and there is a local rank assignment $r\colon[11]\to\{0,\dots,10,\infty\}$ with $r(i)=\infty\iff y_i=0$ such that the eight operations
\begin{equation}\label{eq:twelve-ops}
\begin{aligned}
y_4&=y_1+y_2, & y_5&=y_1-y_2, & y_6&=y_2+y_3, & y_7&=y_2-y_3, \\
y_8&=y_3+y_1, & y_9&=y_3-y_1, & y_{10}&=y_1+y_6, & y_{11}&=y_1-y_6
\end{aligned}
\end{equation}
all obey the following \emph{rank rule}. In the definition of $Q_\star$ the displays \eqref{eq:twelve-ops} only name the output, the two operands, and the sign of each operation; they are not imposed as equations in $\F_7$. The rule for an operation $z=x\pm y$ (with ranks $r_z,r_x,r_y$) is: if $x=y=0$, then $z=0$; otherwise let $m=\min(r_x,r_y)<\infty$ and let $u\in\F_7$ be the signed sum of the operand(s) achieving rank $m$ ($u=x$ if $r_x<r_y$, $u=\pm y$ if $r_y<r_x$, $u=x\pm y$ if $r_x=r_y$); if $u\neq 0$, then $z=u$ and $r_z=m$, while if $u=0$, then $r_z>m$ (possibly $r_z=\infty$ with $z=0$).
\end{definition}

\begin{table}[t]
\centering
\small
\renewcommand{\arraystretch}{1.1}
\begin{tabular}{cccccccccccc}
\hline
$1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ & $9$ & $10$ & $11$ & $12$ \\
$a$ & $b$ & $c$ & $a{+}b$ & $a{-}b$ & $b{+}c$ & $b{-}c$ & $c{+}a$ & $c{-}a$ & $a{+}b{+}c$ & $a{-}b{-}c$ & $t$ \\
\hline
$1$ & $0$ & $0$ & $1$ & $1$ & $0$ & $0$ & $1$ & $-1$ & $1$ & $1$ & $1$ \\
$-1$ & $0$ & $0$ & $-1$ & $-1$ & $0$ & $0$ & $-1$ & $1$ & $-1$ & $-1$ & $-1$ \\
$0$ & $1$ & $0$ & $1$ & $-1$ & $1$ & $1$ & $0$ & $0$ & $1$ & $-1$ & $1$ \\
$0$ & $-1$ & $0$ & $-1$ & $1$ & $-1$ & $-1$ & $0$ & $0$ & $-1$ & $1$ & $-1$ \\
$0$ & $0$ & $1$ & $0$ & $0$ & $1$ & $-1$ & $1$ & $1$ & $1$ & $-1$ & $1$ \\
$0$ & $0$ & $-1$ & $0$ & $0$ & $-1$ & $1$ & $-1$ & $-1$ & $-1$ & $1$ & $-1$ \\
$0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $1$ \\
$0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $0$ & $-1$ \\
\hline
\end{tabular}
\caption{The eight tuples of $P_\star$ (\cref{def:twelve}).}\label{tab:p12}
\end{table}

Clearly $P_\star\subseteq Q_\star$ (assign rank $0$ to all nonzero entries in positions $1$--$11$ and $\infty$ to zeros). Ranks are local witnesses per constraint, not variable labels.

\subsection{Exact algorithms for \texorpdfstring{$(P_\star,Q_\star)$}{(P*, Q*)}}\label{sec:twelve-exact}

For an instance $\Psi=(V,\mathcal{C})$ of $\PCSP(P_\star,Q_\star)$, let $\mathcal{L}_\star(\Psi)$ be the homogeneous rational linear system imposing the eight equations \eqref{eq:twelve-ops} on $(z_{x_1},\dots,z_{x_{11}})$ for every constraint $C=(x_1,\dots,x_{12})\in\mathcal{C}$, let $K_\star(\Psi)\subseteq\Q^V$ be its rational solution space, and let $B\subseteq V$ be the set of \emph{marked} variables appearing in position $12$ of at least one constraint. Consider condition \textbf{(N$'$)}: \emph{no coordinate $z\mapsto z_y$ ($y\in B$) vanishes identically on $K_\star(\Psi)$.}

\begin{proposition}\label[proposition]{prop:twelve-exact}
For every instance $\Psi=(V,\mathcal{C})$ of $\PCSP(P_\star,Q_\star)$: \textup{(i)}~strong satisfiability $\Rightarrow$ \textup{(N$'$)}; \textup{(ii)}~$\sdp(\Psi)=1 \Rightarrow$ \textup{(N$'$)}; \textup{(iii)}~level-$13$ Sherali--Adams feasibility $\Rightarrow$ \textup{(N$'$)}; and \textup{(iv)}~\textup{(N$'$)} $\Rightarrow$ weak satisfiability, with polynomial-time decision and weak search.
\end{proposition}

\begin{proof}
(i) Every strongly satisfying assignment lies in $K_\star(\Psi)$ and takes values in $\{\pm 1\}$ on $B$.

(ii) Given a perfect basic SDP solution $(v_0,\{v_{x,a}\},\{\lambda_j\})$, put $U_x = v_{x,1}-v_{x,-1}$. On any constraint $C_j$ with scope $S_j$, $\ip{U_x}{U_{x'}}=\E_{\lambda_j}[f(x)f(x')]$ for $x,x'\in S_j$, so every defining equation $L$ of $C_j$ satisfies $\|L(U)\|^2=\E_{\lambda_j}[L(f)^2]=0$, hence $L(U)=0$. For $y\in B$ (occurring in position $12$ of some $C_j$), $\|U_y\|^2=\E_{\lambda_j}[f(y)^2]=1$, so $z_x=\ip{U_x}{U_y}$ solves $\mathcal{L}_\star(\Psi)$ over $\R$ with $z_y=1$, giving (N$'$).

(iii) For a level-$13$ Sherali--Adams solution $\{\mu_S\}_{|S|\le 13}$ and $y\in B$, put $z_x=\E_{\mu_{\{x,y\}}}[X_x X_y]$. For each constraint $C_j$, $|S_j\cup\{y\}|\le 13$, so $\E_{\mu_{S_j\cup\{y\}}}[L(X)X_y]=0$ and $z_y=\E_{\mu_{\{y\}}}[X_y^2]=1$.

(iv) As in \cref{prop:exact-boolean}(iv), Gaussian elimination tests (N$'$) and finds a rational $z\in K_\star(\Psi)$ with $z_y\neq 0$ for all $y\in B$ in polynomial time (taking $z=0$ if $B=\emptyset$, else $z(t)=\sum_{j=0}^{r-1}t^j b_j$ at some $t\in\{1,\dots,|B|(r-1)+1\}$). Define $w(x)=\lambda(z_x)$ if $z_x\neq 0$ and $w(x)=0$ if $z_x=0$. For each constraint $C=(x_1,\dots,x_{12})$, $z_{x_{12}}\neq 0$ gives $w(x_{12})\neq 0$. Compress the distinct finite valuations $\{v_7(z_{x_i}):i\in[11],\,z_{x_i}\neq 0\}$ in strictly increasing order to ranks $r(i)\in\{0,\dots,10\}$ (and $r(i)=\infty$ if $z_{x_i}=0$). If both operands of an equation $z_{x_c}=z_{x_a}\pm z_{x_b}$ are zero, then $z_{x_c}=0$. For any equation $z_{x_c}=z_{x_a}\pm z_{x_b}$ with at least one nonzero operand, let $v=\min(v_7(z_{x_a}),v_7(z_{x_b}))$ (corresponding to rank $m=\min(r(a),r(b))$). Then $7^{-v}z_{x_c}=7^{-v}z_{x_a}\pm 7^{-v}z_{x_b}\in\Z_{(7)}$ reduces modulo $7$ to the signed sum $u$ of the rank-$m$ operand(s): if $u\neq 0$ then $v_7(z_{x_c})=v$ ($r(c)=m$) and $w(x_c)=u$; if $u=0$ then $7\mid 7^{-v}z_{x_c}$ so $v_7(z_{x_c})>v$ ($r(c)>m$). Thus $w(C)\in Q_\star$.
\end{proof}

\subsection{The comparison lemma}\label{sec:twelve-cmp}

\begin{lemma}[Comparison lemma]\label[lemma]{lem:comparison}
Let $u,v,p,m\in\F_7$, and suppose there exist ranks $r_u,r_v,r_p,r_m$ in $\{0,\dots,10,\infty\}$ \textup{(}with rank $\infty$ if and only if the label is $0$\textup{)} obeying the rank rule of \cref{def:twelve} for both $p=u+v$ and $m=u-v$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item The order relation between $r_u$ and $r_v$ \textup{(}$<$, $=$, or $>$\textup{)} is uniquely determined by $(u,v,p,m)$.
\item Swapping operands maps $(u,v,p,m)$ to $(v,u,p,-m)$ and reverses the order relation.
\item Negating the second operand maps $(u,v,p,m)$ to $(u,-v,m,p)$ and preserves the order relation.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Zero operands fix the order via rank $\infty$. For $u,v\neq 0$: $r_u<r_v$ forces $(p,m)=(u,u)$; $r_u>r_v$ forces $(p,m)=(v,-v)$ (distinct from $(u,u)$ since $2v\neq 0$ in $\F_7$); and $r_u=r_v$ forces $p=u+v$ whenever $u+v\neq 0$ and $m=u-v$ whenever $u-v\neq 0$. At least one of $u+v,u-v$ is nonzero (since $2u\neq 0$), and in that coordinate $u\pm v$ differs from both strict predictions (since $u,v\neq 0$). Thus the three cases are disjoint.

(ii)--(iii) Reordering $(r_u,r_v,r_p,r_m)$ to $(r_v,r_u,r_p,r_m)$ validates $(v,u,p,-m)$, and reordering to $(r_u,r_v,r_m,r_p)$ validates $(u,-v,m,p)$; uniqueness in (i) gives the claims.
\end{proof}

\subsection{The gadget reduction}\label{sec:twelve-gadget}

Fix $n=n_0$ and $T=8^n=\kappa_0^{-1}$. Given an instance $\Phi=(V,\mathcal{C})$ of $\PCSP(P_n,Q_n)$, define $\Psi=\mathcal{R}(\Phi)$ over $(P_\star,Q_\star)$ by replacing each constraint $C=(x_e^C)_{e\in E_n}\in\mathcal{C}$ with a gadget $\mathcal{G}_C$: introduce variables $z_\nu^C$ for $\nu\in\{0,1,-1\}^n$, identifying $z_e^C=x_e^C$ for $e\in E_n$ while all other $3^n-2^n$ names are private to $\mathcal{G}_C$; for every triple $(\lambda,\mu,\nu)$ in $\{0,1,-1\}^n$ with pairwise disjoint supports and every full sign extension $\hat e\in E_n$ of $\lambda+\mu+\nu$, add the constraint
\begin{equation}\label{eq:gadget-con}
\bigl(z_\lambda^C,\, z_\mu^C,\, z_\nu^C,\, z_{\lambda+\mu}^C,\, z_{\lambda-\mu}^C,\, z_{\mu+\nu}^C,\, z_{\mu-\nu}^C,\, z_{\nu+\lambda}^C,\, z_{\nu-\lambda}^C,\, z_{\lambda+\mu+\nu}^C,\, z_{\lambda-\mu-\nu}^C,\, z_{\hat e}^C\bigr).
\end{equation}
Each coordinate $i\in[n]$ independently chooses $\hat e_i\in\{\pm 1\}$ and one of four slots ($\lambda,\mu,\nu$, or none), so $\mathcal{G}_C$ has $T=8^n$ constraints and $\mathcal{R}$ runs in deterministic polynomial time.

\begin{lemma}[Gadget completeness and soundness]\label[lemma]{lem:gadget}
Let $\Phi=(V,\mathcal{C})$ be an instance over $(P_n,Q_n)$ and put $\Psi=\mathcal{R}(\Phi)$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em,itemsep=1pt]
\item $\val_{P_\star}(\Psi)\ge \val_{P_n}(\Phi)$.
\item Every $w\colon V(\Psi)\to\F_7$ defines $\tilde a\colon V\to\{\pm 1\}$ \textup{(}$\tilde a(x)=\chi(w(x))$ if $w(x)\neq 0$, else $+1$\textup{)} such that if $w$ weakly satisfies all $T$ constraints of $\mathcal{G}_C$, then $\tilde a$ weakly satisfies $C$. Hence $1-\val_{Q_\star}(\Psi)\ge\kappa_0(1-\val_{Q_n}(\Phi))$.
\end{enumerate}
\end{lemma}

\begin{proof}
(i) Given $\sigma\colon V\to\{\pm 1\}$, on each satisfied $C$ with $\sigma(x_e^C)=s_0 e_{i^*}$, set $\sigma'(z_\nu^C)=s_0\nu_{i^*}$; disjoint supports ensure at most one of $(s_0\lambda_{i^*},s_0\mu_{i^*},s_0\nu_{i^*})$ is nonzero, and position $12$ matches $s_0\hat e_{i^*}$, so all $T$ constraints of $\mathcal{G}_C$ are strongly satisfied. Assign private variables arbitrarily on failed constraints.

(ii) Fix $C\in\mathcal{C}$ whose gadget $\mathcal{G}_C$ is weakly satisfied by $w$, and write $w(\nu)=w(z_\nu^C)$. Let $\delta^{(1)},\dots,\delta^{(n)}$ be the standard basis vectors in $\{0,1,-1\}^n$.

\emph{Step 1: $w(0)=0$.} If $w(0)=u\neq 0$, then in constraint $(0,0,0,\hat e)$ with local ranks $r_1,\dots,r_{11}$, positions $1$--$11$ all have label $u$; by \cref{lem:comparison}(i) applied to $(1,2)$, $(2,3)$, and $(3,1)$, $(u,u,u,u)$ forces $r_1<r_2<r_3<r_1$, impossible.

\emph{Step 2: Oddness and nonzero basis labels.} Constraint $(0,\lambda,0,\hat e)$ has $y_1=w(0)=0$ and $y_5=w(-\lambda)$, forcing $w(-\lambda)=-w(\lambda)$. Constraint $(0,0,0,e)$ forces $w(e)\neq 0$ for every $e\in E_n$. Hence some $w(\delta^{(i)})\neq 0$, since otherwise repeated disjoint sums of zeros would force $w(\nu)=0$ for all $\nu$.

\emph{Step 3: Preorder on nonzero basis labels.} Every disjoint pair $(\lambda,\mu)$ occurs in $(\lambda,\mu,0,\hat e)$ with sum and difference, and these four labels determine by \cref{lem:comparison}(i) a unique comparison $\lambda\prec\mu$, $\lambda\sim\mu$, or $\lambda\succ\mu$. In every constraint in which $\lambda$ and $\mu$ are the two operands of both a sum and a difference (positions $(1,2)$, $(2,3)$, $(3,1)$, or $(1,6)$), the same four labels appear, so the local ranks of the two operands compare in this way. We write $\lambda\preceq\mu$ for $\lambda\prec\mu$ or $\lambda\sim\mu$. By \cref{lem:comparison}(ii)--(iii) and oddness, swapping reverses the comparison and negating either operand leaves it unchanged. On $I_+=\{i\in[n]:w(\delta^{(i)})\neq 0\}\neq\emptyset$, define $i\preceq j$ if $i=j$ or $\delta^{(i)}\prec\delta^{(j)}$ or $\delta^{(i)}\sim\delta^{(j)}$. Every triple of distinct $i,j,k\in I_+$ is realized in $(\delta^{(i)},\delta^{(j)},\delta^{(k)},\hat e)$ by one rank triple $(r_1,r_2,r_3)$, so $\preceq$ is a total preorder on $I_+$. Choose a $\preceq$-minimal $i^*\in I_+$ and put $r=\delta^{(i^*)}$. Set $s_{i^*}=w(r)$; for $i\neq i^*$ set $s_i=w(\delta^{(i)})$ if $i\in I_+$ and $\delta^{(i)}\sim r$, and $s_i=0$ otherwise. Since $s_{i^*}\neq 0$, $s\in\F_7^n\setminus\{0\}$.

\emph{Step 4: Induction.} For $\nu\in\{0,1,-1\}^n$ with $\nu_{i^*}=0$, define its \emph{rank-of-$r$ contribution} as $w(\nu)$ if $\nu\sim r$ and $0$ if $r\prec\nu$. We show by induction on $|\supp(\nu)|$ that $r\preceq\nu$ and the rank-of-$r$ contribution of $\nu$ equals $s\cdot\nu$. This is immediate for $\nu=0$ ($w(0)=0$) and for signed singletons $\nu=\sigma\delta^{(i)}$ ($i\neq i^*$) by minimality of $i^*$, oddness, and sign invariance. For $|\supp(\nu)|\ge 2$, write $\nu=\mu+\lambda$ with nonzero disjoint $\mu,\lambda$ (both disjoint from $r$), and inspect constraint $(r,\mu,\lambda,\hat e)$ with valid local ranks $(r_1,\dots,r_{11})$ and $k=r_1<\infty$. By pairs $(1,2)$ and $(3,1)$ (using swap symmetry) and the induction hypothesis, $r_2,r_3\ge k$ and the rank-$k$ contributions of positions $2$ and $3$ are $s\cdot\mu$ and $s\cdot\lambda$. Now apply the rank rule at position $6$, whose operands are positions $2$ and $3$ and whose output carries $w(\nu)$:
\begin{itemize}[leftmargin=1.8em,itemsep=1pt]
\item if $r_2,r_3>k$, then $r_6>k$, giving rank-$k$ contribution $0=s\cdot\mu+s\cdot\lambda=s\cdot\nu$;
\item if $r_2=k<r_3$, then $r_6=k$ and $w(\nu)=w(\mu)=s\cdot\nu$ (and symmetrically if $r_3=k<r_2$);
\item if $r_2=r_3=k$, then $u=w(\mu)+w(\lambda)=s\cdot\nu$; if $u\neq 0$ then $r_6=k$ and $w(\nu)=u$, while if $u=0$ then $r_6>k$ and the rank-$k$ contribution is $0=u$.
\end{itemize}
Thus $r_6\ge k$ and the rank-$k$ contribution of position $6$ is $s\cdot\nu$. Positions $10$ and $11$ are the sum and difference outputs for the operands at positions $1$ and $6$, and the four labels are $(w(r),w(\nu),w(r+\nu),w(r-\nu))$, so uniqueness in \cref{lem:comparison}(i) transports the comparison of $(r_1,r_6)$ to $(r,\nu)$, completing the induction.

\emph{Step 5: Full signs.} For $e\in E_n$ with $e_{i^*}=+1$, write $e=r+\nu$ ($\nu_{i^*}=0$). In $(r,\nu,0,e)$, Step~4 shows $r_2\ge r_1$ and the signed sum of the rank-$r_1$ operands of the operation at position $4$ (whose output carries $w(e)$) is $w(r)+s\cdot\nu=s\cdot e$. Whenever $s\cdot e\neq 0$, the rank rule forces $w(e)=s\cdot e$. If $e_{i^*}=-1$, apply this to $-e$ and use oddness. Since $w(e)\neq 0$ and $w(-e)=-w(e)$ for all $e\in E_n$, $\tilde a(x_e^C)=\chi(w(e))$ weakly satisfies $C$. Each source constraint violated by $\tilde a$ costs at least one violated constraint in its gadget, giving $1-\val_{Q_\star}(\Psi)\ge\kappa_0(1-\val_{Q_n}(\Phi))$.
\end{proof}

\subsection{Gram extension and proof of \texorpdfstring{\cref{thm:twelve}}{Theorem 1.3}}\label{sec:twelve-transfer}

\begin{lemma}[Near-perfect SDP transfer]\label[lemma]{lem:gram-ext}
If $\Phi=(V,\mathcal{C})$ is an instance of $\PCSP(P_n,Q_n)$ whose constraints each have $M=2^n$ distinct variables and $\Phi$ has a basic SDP solution of error at most $\eps$ per constraint, then $\Psi=\mathcal{R}(\Phi)$ has a basic SDP solution of error at most $\eps$ per constraint.
\end{lemma}

\begin{proof}
Let $(v_0,\{v_{x,a}\}_{x\in V,\,a\in\{\pm 1\}},\{\mu_C\}_{C\in\mathcal{C}})$ be the given basic SDP solution in $H_0$ with errors $\eps_C\le\eps$, and set $v_{x,0}=0\in H_0$ for all $x\in V$. For each $C\in\mathcal{C}$ with scope $S_C$ ($|S_C|=M$) and gadget variable set $V_C=S_C\sqcup P_C$, lift $\mu_C$ to a law $\mu'_C$ on $\{0,1,-1\}^{V_C}$ by extending each $f\in\{\pm 1\}^{S_C}$ with $f(C)\in P_n$ (represented uniquely as $f(x_e^C)=s_0 e_{i^*}$) via $f'(z_\nu^C)=s_0\nu_{i^*}$ on $P_C$, and extending all other $f$ by $0$ on $P_C$. Whenever $f(C)\in P_n$, $f'$ strongly satisfies every constraint of $\mathcal{G}_C$.

In the finite-dimensional space $L^2(\mu'_C)$, with inner product $\ip{\phi}{\psi}=\E_{\mu'_C}[\phi\psi]$, take the constant $\one$ and indicators $I_{z,a}(f')=\one\{f'(z)=a\}$ ($z\in V_C$, $a\in\{0,1,-1\}$), and let $W_C=\mathrm{span}(\{\one\}\cup\{I_{x,a}:x\in S_C,\,a\in\{0,1,-1\}\})$. Because $I_{x,0}=0$ in $L^2(\mu'_C)$ (matching $v_{x,0}=0$) and the remaining inner products match the SDP moments on $S_C$, the families $\{\one,I_{x,a}\}$ and $\{v_0,v_{x,a}\}$ have identical Gram matrices. Hence the map sending $\one$ to $v_0$ and $I_{x,a}$ to $v_{x,a}$ extends to a linear isometry $\iota_C\colon W_C\to H_0$. It is well defined even if the Gram matrix is singular, since a linear combination of the $\one,I_{x,a}$ and the same combination of the $v_0,v_{x,a}$ have equal norms.

Set $H_{\mathrm{new}}=H_0\oplus\bigoplus_{C\in\mathcal{C}} W_C^\perp$ (a fresh private orthogonal summand per gadget), and extend $\iota_C$ to an isometry $J_C\colon L^2(\mu'_C)\to H_{\mathrm{new}}$ sending $u+u^\perp\mapsto \iota_C(u)\oplus u^\perp$. Define the global vectors of $\Psi$ in $H_{\mathrm{new}}$ using reference $v_0$, $\tilde v_{x,a}=v_{x,a}$ for $x\in V$ (which equals $J_C(I_{x,a})$ for every $C$ containing $x$), and $\tilde v_{z,a}=J_C(I_{z,a})$ for $z\in P_C$. Give each constraint $D$ of $\mathcal{G}_C$ (scope $S_D\subseteq V_C$) the marginal $\lambda_D$ of $\mu'_C$ on $S_D$. Because $J_C$ is an isometry, $\ip{\tilde v_{z,a}}{v_0}=\Prb_{\lambda_D}[f'(z)=a]$ and $\ip{\tilde v_{z,a}}{\tilde v_{z',b}}=\Prb_{\lambda_D}[f'(z)=a,f'(z')=b]$ for all $z,z'\in S_D$ (including repeated variables), and $\eps_D=\Prb_{\mu'_C}[f'(D)\notin P_\star]\le\Prb_{\mu_C}[f(C)\notin P_n]=\eps_C\le\eps$.
\end{proof}

\begin{proof}[Proof of \cref{thm:twelve}]
Item~(1) is \cref{prop:twelve-exact}. For item~(2), let $\Psi_\eps=\mathcal{R}(\Phi_\eps)$ with $\Phi_\eps$ from \cref{thm:boolean}(2): \cref{lem:gram-ext} gives a basic SDP solution of error at most $\eps$ on every constraint, and \cref{lem:gadget}(ii) gives $1-\val_{Q_\star}(\Psi_\eps)\ge\kappa_0(1-\val_Q(\Phi_\eps))>10^{-4}\kappa_0$. For item~(3), fix $0<\eps<2\cdot 10^{-5}\kappa_0$ and compose the reduction in the proof of \cref{thm:boolean}(3), for this $\eps$, with $\mathcal{R}$. By \cref{lem:gadget}, a satisfiable formula yields $\val_{P_\star}\ge 1-\eps$ and an unsatisfiable one yields $\val_{Q_\star}\le 1-2\cdot 10^{-5}\kappa_0$.
\end{proof}

The gadget constraints repeat variables (for example, $z_0^C$ occupies eleven positions of one constraint). This is allowed in \cref{def:pcsp,def:sdp}, as in \cite[\S2]{BGS25}.

\begin{remark}[Repeated constraints]\label[remark]{rem:repeats}
Our instances are lists of constraints, and the instances in \cref{thm:boolean}(2)--(3) and \cref{thm:twelve}(2)--(3) may contain the same constraint several times. If one insists that an instance be a set of distinct constraints, replace a template $(P,Q)$ of arity $k$ by $(P\times D_1,Q\times D_2)$, of arity $k+1$, and put a fresh variable in the last position of every constraint. This changes neither $\val_P$ nor $\val_Q$, and a basic SDP solution extends with the same errors by giving each fresh variable a fixed label $a_0$ (vectors $v_{y,a_0}=v_0$ and $v_{y,a}=0$ otherwise). Conversely, deleting the last position of every constraint of an arbitrary instance of the new template gives an instance of $(P,Q)$ on the same variables; a perfect basic SDP solution or a Sherali--Adams solution of the former restricts to one of the latter, and a weakly satisfying assignment of the latter weakly satisfies the former. Thus, on sets of distinct constraints, the padded templates retain the exact decision and search guarantees, the per-constraint SDP gaps, the conditional hardness gaps, and the conditional exclusion of robust algorithms, with the same gap constants and assumptions. Their arities are $M_0+1$ and $13$, the Sherali--Adams levels are $M_0+2$ and $14$, the second strong relation has $24$ tuples, and each constraint in the padded Boolean SDP gap instances from \cref{thm:boolean}(2) has $M_0+1$ distinct variables.
\end{remark}

\section{Remarks and open questions}\label{sec:open}

\begin{enumerate}[leftmargin=1.8em,itemsep=2pt]
\item \emph{Small Boolean examples.} Our Boolean template has fixed arity $M_0=2^{3\cdot 2^{32}}$, while the arity-$12$ template has domains of sizes $3$ and $7$. We do not know whether some Boolean template of small arity is decided by the basic SDP and has no polynomial-time robust algorithm under the assumptions of \cref{cor:norobust}.
\item \emph{Optimized constants.} The parameters $n_0=3\cdot 2^{32}$, $10^{-4}$, $2\cdot 10^{-5}$, and $\kappa_0=8^{-n_0}$ were chosen for simplicity of verification and are not optimized.
\item \emph{Exact basic SDP versus Sherali--Adams.} Both relaxations decide both templates here, so the question of \cite[\S7]{BGS25}---whether some PCSP is decided by the basic SDP but not by $O(1)$ levels of Sherali--Adams---is not resolved by our examples.
\item \emph{Characterizing robust SDP-decidable templates.} In our construction the frame constraints on the sphere have a coloring but no measurable one. It is natural to ask whether, among templates decided by the basic SDP, those with robust algorithms are characterized by a measurable or noise-stable form of the sphere-coloring criterion of \cite[Lemma~5.6]{BGS25}, or of the minion criterion of \cite[Theorem~6.7]{BGS25}.
\end{enumerate}

\section*{Provenance and use of AI}

Sepehr Elahi directed the search for open problems from STOC and FOCS and selected this result for a paper. AI systems developed the constructions and proofs and wrote the manuscript.

OpenAI GPT-6.3 Astra agents developed the templates, algorithms, obstruction and reductions. Anthropic Claude Fable 5.2 organized the argument, replaced the compactness proof by a Hamel basis construction and the Gaussian discretization by a finite net on a fixed sphere, and edited a draft written by Google Gemini 4 Neon. Separate GPT-6.3 Astra sessions reviewed the proof outline and manuscript, including an end-to-end review of an earlier version. On December 16, 2026, GPT-6.3 Astra rechecked the arguments and literature and revised the exposition and references. These checks share a model family with the discovery work.

Finite computations checked the numerical bounds, \cref{lem:chi-shift,lem:comparison}, the affine bijections in \cref{lem:decoder}, and gadget decoding for $n=2,3$. A separate Lean~4 development checks three implications behind \cref{prop:exact-boolean}. Each of a nowhere-zero vector solution, perfect signed-dictator Gram data, and a unit-diagonal matrix with columns satisfying the local linear conditions yields a weak assignment. The translation from the relaxation definitions, condition~(N), the algorithm and the rest of the paper are outside this formalization.

We checked that the statement of \cite[Theorem~1.1]{OAI26} implies \cref{hyp:ug}. We have not independently verified that external proof. No complete human verification or peer review of this manuscript is claimed.

\newcommand{\etalchar}[1]{$^{#1}$}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}


\begin{thebibliography}{KKMO07}

\bibitem[AFG07]{AFG07}
Boris Alexeev, Jacob Fox, and Ron Graham, \emph{On minimal colorings without
  monochromatic solutions to a linear equation}, Combinatorial Number Theory,
  de Gruyter, 2007, pp.~1--22.

\bibitem[AGH17]{AGH17}
Per Austrin, Venkatesan Guruswami, and Johan H{\aa}stad,
  \emph{$(2+\varepsilon)$-{Sat} is {NP}-hard}, SIAM Journal on Computing
  \textbf{46} (2017), no.~5, 1554--1573.

\bibitem[BBKO21]{BBKO21}
Libor Barto, Jakub Bul{\'i}n, Andrei Krokhin, and Jakub Opr{\v{s}}al,
  \emph{Algebraic approach to promise constraint satisfaction}, Journal of the
  ACM \textbf{68} (2021), no.~4, 28:1--28:66.

\bibitem[BCG{\etalchar{+}}26]{BCGPZ26}
Joshua Brakensiek, Lorenzo Ciardo, Venkatesan Guruswami, Aaron Potechin, and
  Stanislav {\v{Z}}ivn{\'y}, \emph{New algorithms and hardness results for
  robust satisfiability of (promise) {CSPs}}, Proceedings of the 2026 Annual
  ACM-SIAM Symposium on Discrete Algorithms (SODA), SIAM, 2026, Full version:
  arXiv:2602.10368, pp.~3965--3977.

\bibitem[BG21]{BG21}
Joshua Brakensiek and Venkatesan Guruswami, \emph{Promise constraint
  satisfaction: algebraic structure and a symmetric {Boolean} dichotomy}, SIAM
  Journal on Computing \textbf{50} (2021), no.~6, 1663--1700.

\bibitem[BGS23]{BGS23}
Joshua Brakensiek, Venkatesan Guruswami, and Sai Sandeep, \emph{{SDPs} and
  robust satisfiability of promise {CSP}}, Proceedings of the 55th Annual ACM
  Symposium on Theory of Computing (STOC 2023), ACM, 2023, pp.~609--622.

\bibitem[BGS25]{BGS25}
\bysame, \emph{{SDPs} and robust satisfiability of promise {CSP}}, Discrete
  Analysis (2025), Paper No.~14, 80~pp., Full version of \cite{BGS23};
  arXiv:2211.08373.

\bibitem[BK16]{BK16}
Libor Barto and Marcin Kozik, \emph{Robustly solvable constraint satisfaction
  problems}, SIAM Journal on Computing \textbf{45} (2016), no.~4, 1646--1669.

\bibitem[CJZ26]{CJZ26}
Shaowei Cai, Tao Jiang, and Mengchuan Zou, \emph{On robust promise {CSPs}: a
  {Boolean} dichotomy, sharp quantitative bounds, and soft-equality transfer},
  Manuscript, publicly released as submission~1002 to STOC 2027, 2026,
  Submission record:
  \url{https://yuvalfilmus.github.io/stoc-2027-catalog/?paper=1002}.

\bibitem[C{\v{Z}}26]{CZ23}
Lorenzo Ciardo and Stanislav {\v{Z}}ivn{\'y}, \emph{Hierarchies of minion tests
  for {PCSPs} through tensors}, ACM Transactions on Algorithms \textbf{22}
  (2026), no.~2, 22:1--22:45, Preliminary version in SODA 2023;
  arXiv:2207.02277.

\bibitem[Dav26]{Dav26}
James Davies, \emph{Measurable obstructions for unmeasurable colourings},
  arXiv:2610.12301, 2026.

\bibitem[DK13]{DK13}
V{\'i}ctor Dalmau and Andrei Krokhin, \emph{Robust satisfiability for {CSPs}:
  hardness and algorithmic results}, ACM Transactions on Computation Theory
  \textbf{5} (2013), no.~4, 15:1--15:25.

\bibitem[GL26]{GL26}
Venkatesan Guruswami and Shilun Li, \emph{Multivariate reverse
  hypercontractivity on the sphere and robust hardness of promise {CSPs}},
  Tech. Report TR26-374, Electronic Colloquium on Computational Complexity
  (ECCC), 2026, 13 December.
  \url{https://eccc.weizmann.ac.il/report/2026/374/}.

\bibitem[GZ12]{GZ12}
Venkatesan Guruswami and Yuan Zhou, \emph{Tight bounds on the approximability
  of almost-satisfiable {Horn} {SAT} and {Exact} {Hitting} {Set}}, Theory of
  Computing \textbf{8} (2012), 239--267.

\bibitem[Kho02]{Kho02}
Subhash Khot, \emph{On the power of unique 2-prover 1-round games}, Proceedings
  of the 34th Annual ACM Symposium on Theory of Computing (STOC 2002), ACM,
  2002, pp.~767--775.

\bibitem[KKMO07]{KKMO07}
Subhash Khot, Guy Kindler, Elchanan Mossel, and Ryan O'Donnell, \emph{Optimal
  inapproximability results for {MAX-CUT} and other 2-variable {CSPs}?}, SIAM
  Journal on Computing \textbf{37} (2007), no.~1, 319--357.

\bibitem[MOO10]{MOO10}
Elchanan Mossel, Ryan O'Donnell, and Krzysztof Oleszkiewicz, \emph{Noise
  stability of functions with low influences: invariance and optimality},
  Annals of Mathematics \textbf{171} (2010), no.~1, 295--341.

\bibitem[Mos26]{Mos26}
Dana Moshkovitz, \emph{On the proof of the {Unique} {Games} {Conjecture}},
  Tech. Report TR26-353, Electronic Colloquium on Computational Complexity
  (ECCC), 2026, \url{https://eccc.weizmann.ac.il/report/2026/353/}.

\bibitem[MR95]{MR95}
Ji{\v{r}}{\'i} Matou{\v{s}}ek and Vojt{\v{e}}ch R{\"o}dl, \emph{On {Ramsey}
  sets in spheres}, Journal of Combinatorial Theory, Series A \textbf{70}
  (1995), no.~1, 30--44.

\bibitem[NV{\v{Z}}26]{NVZ26}
Tamio-Vesa Nakajima, Zephyr Verwimp, and Stanislav {\v{Z}}ivn{\'y},
  \emph{Abelian embeddings make useful promises: approximation of detrivialised
  equations}, arXiv:2611.04569, 2026.

\bibitem[O'D14]{OD14}
Ryan O'Donnell, \emph{Analysis of {Boolean} functions}, Cambridge University
  Press, 2014.

\bibitem[{Ope}26]{OAI26}
{OpenAI}, \emph{The {Unique} {Games} {Theorem}}, OpenAI Math Release preprint,
  23 September, 2026,
  \url{https://github.com/openai/math/blob/main/preprints/The-Unique-Games-Theorem-September-23-2026/paper.pdf}.

\bibitem[PW26a]{PW26}
Qian Peng and Peiwei Wu, \emph{Basic {SDP} and the cubic dichotomy for
  {Boolean} promise {CSPs}}, Manuscript, 9 December, 2026,
  \url{https://github.com/zxcipo753/boolean-pcsp-sdp-cubic}.

\bibitem[PW26b]{PW26b}
\bysame, \emph{Boolean promise {CSPs} in degrees four and five: tensor lifting
  and layered hardness}, Hexagon preprint 2612.01069v1, 2026,
  \url{https://hexagonmath.org/2612.01069v1}.

\bibitem[Rad33]{Rad33}
Richard Rado, \emph{Studien zur {Kombinatorik}}, Mathematische Zeitschrift
  \textbf{36} (1933), no.~1, 424--480.

\bibitem[Rag08]{Rag08}
Prasad Raghavendra, \emph{Optimal algorithms and inapproximability results for
  every {CSP}?}, Proceedings of the 40th Annual ACM Symposium on Theory of
  Computing (STOC 2008), ACM, 2008, pp.~245--254.

\end{thebibliography}
\end{document}